\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}
\hypersetup{pdftitle={Sequential rounds for Gaussian diffusion sampling: exact versus approximate scores}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm{F}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Fint}{\mathcal{F}^{\mathrm{int}}_A}
\newcommand{\Fpt}{\mathcal{F}^{\mathrm{pt}}_A}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\logp}{\log_+}

\crefname{equation}{}{}
\Crefname{equation}{Equation}{Equations}

\begin{document}

\title[Sequential rounds for Gaussian diffusion sampling]{Sequential rounds for Gaussian diffusion sampling:\\ exact versus approximate scores}
\author{Kunal Tyagi}

\begin{abstract}
We study how many sequential rounds of score queries a diffusion sampler needs when the score is known only up to a regression error. The targets are the centred Gaussians $\N(0,I-B/2)$ on $\R^d$ with unknown $0\preceq B\preceq I$, so the condition number is at most $2$. A sampler makes at most $d^\beta$ queries, $0<\beta<1$, organised in rounds, and must reach a fixed total variation tolerance. With exact scores one round of $\lceil\tfrac12\log_2 d\rceil$ queries suffices. Over all score oracles whose integrated excess denoising loss is at most $d^{-2A}$, the minimax number of rounds is $\Theta(\log\log d)$ for every $A\ge 11$. The lower bound holds for every $A>0$, even when the loss bound holds at every noise level, and the upper bound uses fewer than $18\log d$ queries. The same holds for noise prediction and for flow-matching velocity prediction. If in addition the residual has Jacobian at most $\eta$ and second derivative at most $d^{-1/2}$, the minimax number of rounds is $\Theta(1+\log_+\frac{\log d}{1+\log(1/\eta)})$. All statements are asymptotic: the lower bound exceeds one round only when $\log d$ is above $10^4$, and the upper bound uses exact real arithmetic. The results say nothing about networks produced by training.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Diffusion models \cite{ho2020ddpm,song2021sde} and flow matching \cite{lipman2022flow} generate a sample by querying a learned function of a noisy point and a noise level. The function is fitted by least squares, and the natural measure of its accuracy is its mean-square distance, at each noise level and under the law of the noisy data, to the true score, or equivalently to the conditional mean of the noise or of a velocity. Queries that do not depend on each other's answers can be evaluated in parallel. The number of sequential rounds of queries is then a basic measure of the latency of sampling. This paper asks how that number depends on whether the score is exact or only accurate in mean square.

We answer the question for a family of targets in which exact scores make the problem easy. Let $B$ be an unknown symmetric $d\times d$ matrix with $0\preceq B\preceq I$, put $C=I-B/2$ and let the target be $\N(0,C)$. For $0\le s\le 1/2$ let
\begin{equation}\label{eq:Ys}
 Y_s=\sqrt{2s}\,X+\sqrt{1-2s}\,G,\qquad X\sim\N(0,C),\ G\sim\N(0,I)\ \text{independent}.
\end{equation}
Then $Y_s\sim\N(0,I-sB)$, $Y_0=G$ is pure noise and $Y_{1/2}=X$ is a target sample. The parameter $s=e^{-2u}/2$ is the variance-preserving noising at time $u$. The negative score of $Y_s$ is $y\mapsto R_sy$ with $R_s=(I-sB)^{-1}$. A score oracle is a function $F(s,y)$, and its integrated excess loss is
\begin{equation}\label{eq:risk}
 \mathcal R(F)=2\int_0^{1/2}\E\norm{F(s,Y_s)-R_sY_s}^2\,ds .
\end{equation}
For a regression label $Z$ with $\E[Z\mid Y_s]=R_sY_s$, the quantity $\E\norm{F(s,Y_s)-R_sY_s}^2$ is exactly the excess of the squared loss of $F(s,\cdot)$ over its minimum, so $\mathcal R(F)$ is the excess of the usual denoising loss at a uniformly random level. A sampler chooses its queries $(s,y)$ in rounds: all queries of a round are fixed before any of their answers is seen. Computation between rounds is free and may use private randomness.

\subsection{Results}
Write $\Fint$ for the set of jointly Borel functions $F$ with $\mathcal R(F)\le d^{-2A}$, and $\Fpt\subset\Fint$ for those with $\E\norm{F(s,Y_s)-R_sY_s}^2\le d^{-2A}$ for every $s\in[0,1/2]$. Both depend on $B$. The precise model is in \cref{sec:model}, and the explicit forms of the following statements are in \cref{sec:results}.

\begin{theorem}\label{thm:intro}
Fix $0<\beta<1$ and $0<\tau<1$, and allow at most $\lfloor d^\beta\rfloor$ queries.
\begin{enumerate}
\item[(a)] With the exact oracle $F(s,y)=R_sy$, one round of $\lceil\frac12\log_2d\rceil$ queries gives total variation at most $d^{-1/2}$ for every $0\preceq B\preceq I$.
\item[(b)] Let $A\ge 11$. The smallest number of rounds for which some sampler has worst-case total variation at most $\tau$ over all $B$ and all $F\in\Fint$ is $\Theta_{A,\beta}(\log\log d)$. The same holds for $\Fpt$. The lower bound holds for every fixed $A>0$, and the upper bound is attained with fewer than $18\log d$ queries.
\item[(c)] The same holds for oracles that predict the noise $G$ from $Y_s$ at a uniform level, and for oracles that predict the velocity $X-G$ from $(1-t)G+tX$ at a uniform time $t\in[0,1]$, with the corresponding excess losses.
\end{enumerate}
\end{theorem}

So exact scores need one round, while scores that are accurate in mean square to within $d^{-11}$ need a number of rounds that grows with $d$. The separation is caused by the oracle class alone. The targets are the same, and for exact scores even the hard instances are easy.

The second result asks whether regularity of the fitted function removes the obstruction. Let $e_s(y)=F(s,y)-R_sy$ denote the residual.

\begin{theorem}\label{thm:intro-smooth}
Fix $0<\beta<1$, $A\ge 11$ and $0<\tau<1$. For $0<\eta\le 1/8$ consider the oracles $F\in\Fint$ that are twice continuously differentiable in $y$ with $\sup_{s,y}\norm{D_ye_s(y)}_\op\le\eta$ and $\sup_{s,y}\norm{D^2_ye_s(y)}\le d^{-1/2}$. With at most $\lfloor d^\beta\rfloor$ queries, the minimax number of rounds is
\[
 \Theta_{A,\beta}\Big(1+\logp\frac{\log d}{1+\log(1/\eta)}\Big),\qquad \logp x=\max\{0,\log x\},
\]
uniformly in $\eta$ and for $d\ge d_0(A,\beta,\tau)$. The lower bound is attained by gradients of smooth even potentials.
\end{theorem}

A Jacobian error of order $\exp(-(\log d)^\alpha)$ with $\alpha<1$ therefore still forces order $\log\log d$ rounds, while a polynomially small Jacobian error allows a bounded number. \Cref{prop:lip} shows that the bounded number survives without the second-derivative condition when the residual is $d^{-\kappa}$-Lipschitz for a fixed $\kappa>0$.

\subsection{What the results do and do not say}
Both theorems are minimax statements over classes of oracles defined by a population loss and, in \cref{thm:intro-smooth}, by derivative bounds. The oracles that realise the lower bounds are constructed for the purpose. They return a polynomial truncation of the score on typical inputs and something cheaper elsewhere. The results say nothing about the functions that a given network architecture and training procedure produce. They say that a guarantee stated only through the denoising loss, even an extremely small one, cannot by itself certify sampling in fewer than order $\log\log d$ rounds.

All statements are asymptotic in $d$. With the constants that the proofs give, the lower bound in (b) shows that two rounds are necessary only when $\log d\ge 1.6\cdot10^4$ (at $A=1$, $\beta=0.1$), and $\log d\ge 1.8\cdot10^5$ at $A=11$, $\beta=1/2$ (\cref{rem:constants}). The error bound of the sampler in (b) is below $0.05$ only when $\log d\ge 510$. The sampler uses exact real arithmetic. It interpolates at tiny noise levels with large coefficients, and it fails in binary floating point already at $d=65{,}536$ (\cref{sec:numerics}). The accuracy $d^{-22}$ that the upper bound assumes is far beyond what training achieves.

\subsection{Ideas of the proofs}
In the lower bound, the matrix $B=O\Lambda O^\top$ has the public eigenvalues $i/L$ for $0\le i\le L$, where $L=\lceil\log d\rceil$, with equal multiplicities and a Haar-random eigenbasis $O$. The oracle returns $y$ unless the energies of $y$ in all eigenspaces match their typical values under $\N(0,I-sB)$. If they do, it returns the Neumann series of $R_sy$ truncated at a degree $r(s)$ chosen so that the loss is at most $d^{-2A}$. A deferred-exposure argument shows that every query of a round has the form $O^\top y=\sum_lp_l(\Lambda)g_l$ with independent standard Gaussian vectors $g_l$ and polynomials $p_l$ whose degree is controlled by the previous rounds. The energy gate then forces the nonnegative polynomial $\sum_lp_l^2$ to be close to $1-sx$ at the grid points. Since $1-sx=-1$ at $x=2/s$, Lagrange extrapolation shows that a passed gate requires $s\le d^{-c/k}$, where $k$ is the degree. At such levels the truncation degree $r(s)$ is only $O(k)$. The degree therefore grows by at most a constant factor per round, while a target sample needs degree of order $\log d$. This is the classical mechanism by which degree bounds parallel depth \cite{kung1976}, here enforced by the oracle.

For the upper bound, two Gaussian seeds are used. Probes are formed in pairs with a common centre built from the other seed and a shared fresh perturbation, so that each probe has exactly the law $\N(0,I-sB)$ of the training data at its level, and the difference of the two answers is $R_sg$ up to the oracle error. Random interpolation levels let the integrated loss control every probe. Interpolation at $3k$ small levels then recovers $B^jg$ for $j<2k$ from $B^jg$ for $j<k$, so the degree doubles in each round. A reserved Gaussian perturbation turns the final small error into a small total variation.

\subsection{Relation to earlier work}
\emph{Query complexity with approximate scores.} Xun and Price \cite{xun2026query} prove that, with score estimates of polynomial accuracy in an $L^p$ sense, sampling general $d$-dimensional distributions needs $\widetilde\Omega(\sqrt d)$ adaptive score queries. Chen, Chen, Chewi, Lu, Wang and Zhang \cite{chen2026settling} give a sampler with about $\sqrt d$ queries for distributions with bounded second moment, together with a trade-off between the number of queries and robustness to score error that they prove tight. Wang and Zhang \cite{wang2026score} determine the minimax number of score evaluations for smoothed distributions on a cube in terms of a weighted $L^2$ score error. These works count total queries for broad classes of targets. We count rounds, with a polylogarithmic number of queries, for a single family of Gaussians on which exact scores need one round.

\emph{Rounds and consistency tests.} Kou and Wang \cite{kou2026parallel} prove polynomial lower bounds on the number of rounds of parallel diffusion samplers with score oracles of inverse-polynomial mean-square error: $\widetilde\Omega(d^{1/3})$ for near-isotropic Gaussian mixtures and $\Omega(d)$ for anisotropic boxes. Their oracles answer according to consistency tests on earlier blocks. Our energy gate is a test of this kind. The idea of hiding information so that each round of queries uncovers only a little more of it goes back to Nemirovski's lower bound for parallel nonsmooth convex optimization \cite{nemirovski1994} and to the zero-chains of Carmon, Duchi, Hinder and Sidford \cite[Definitions 3 and 4]{carmon2020}. Their constructions do not give a statement about a single Gaussian family, which is what the comparison with exact scores requires.

\emph{Exact oracles for Gaussians.} For exact matrix-vector queries with the precision matrix, Chewi, de Dios Pont, Li, Lu and Narayanan \cite{chewi2024query} reduce adaptive algorithms to block Krylov methods and prove $\Omega(\min\{\sqrt\kappa\log d,d\})$ lower bounds. Zhou and Suzuki \cite{zhou2026gaussian} prove lower bounds that match the upper bounds over wide ranges of $\kappa$ and accuracy, using a hidden eigenbasis among other constructions. Dogariu \cite{dogariu2026sharp} proves $\Omega_\kappa(\log d)$ depth lower bounds for parallel log-concave sampling and determines the depth-width trade-off for Gaussians. With exact smoothed scores, which give access to resolvents, Liu \cite{liu2026smoothed} obtains query counts logarithmic in $\kappa$ by sinc quadrature, and Becker, Kargin, Hassibi, Ozdaglar and Parrilo \cite{becker2026elliptic} construct elliptic schedules and prove minimax optimality among oblivious score-span algorithms. Part (a) of \cref{thm:intro} is a simple instance of this rational approach: a Gauss-type quadrature for $\sqrt{1-x}$ evaluated with resolvent queries at fixed levels. We do not optimise its constant.

\emph{Deferred exposure.} Our representation of adaptive queries (\cref{lem:exposure}) is the deferred-rotation argument of \cite[Lemma 9.2]{openai2026subpoly}, which builds on the reduction to block Krylov algorithms in \cite[Section 5.3 and Lemma 39]{chewi2024query}. Those arguments treat one query at a time with linear replies. We need batches of queries and replies of the nonlinear form $O\phi(s,O^\top y)$, and we give the complete argument in that setting.

\emph{Open problems stated earlier.} Liu \cite[p.~3]{liu2026smoothed} writes that ``Extensions beyond Gaussians, general score-error guarantees, and exact-query converses remain open.'' \Cref{thm:intro} answers a question of the second kind for the round complexity of the Gaussian family above.

\emph{What is new.} To our knowledge the following are new: the separation between one round with exact scores and $\Theta(\log\log d)$ rounds with mean-square-accurate scores on a single Gaussian family; the matching sampler for mean-square-accurate scores; and the round law of \cref{thm:intro-smooth} for smooth oracles. The gating idea, the deferred exposure and the degree mechanism are adapted from the works cited above, and part (a) uses a classical quadrature.

\subsection{Organization}
\Cref{sec:model} sets up the model and collects elementary facts. \Cref{sec:results} states the results with explicit constants. \Cref{sec:tools} proves the deferred-exposure lemma and the extrapolation lemma. \Cref{sec:lower,sec:upper,sec:transfer} prove the three parts of \cref{thm:main}. \Cref{sec:smooth} treats smooth oracles. \Cref{sec:numerics} describes the computer checks and the loss of precision in floating point. \Cref{sec:discussion} discusses limitations and open problems.

\section{Model and notation}\label{sec:model}

\subsection{Notation}
Throughout, $d\ge2$, $\log$ is the natural logarithm, $\norm{\cdot}$ is the Euclidean norm of vectors and the operator norm of matrices, and $\preceq$ is the Loewner order. For a $k$-linear map $T$ from $(\R^d)^k$ to $\R^d$ or $\R$ we write $\norm{T}=\sup\{\norm{T(v_1,\dots,v_k)}:\norm{v_i}\le1\}$. In particular $\norm{D_y^2e(y)}$ is the norm of the second derivative as a bilinear map into $\R^d$. For a polynomial $p$, $[x^j]p$ is its coefficient of $x^j$. The total variation distance is $\TV(\mu,\nu)=\sup_S\abs{\mu(S)-\nu(S)}$.

The matrix $B$ is symmetric with $0\preceq B\preceq I$, $C=C_B=I-B/2$, and $\frac12I\preceq C\preceq I$. For $0\le s\le 1/2$, $\Sigma_s=I-sB$, $P_s=\N(0,\Sigma_s)$ and $R_s=\Sigma_s^{-1}$. By \eqref{eq:Ys}, $Y_s\sim P_s$. We use repeatedly that
\begin{equation}\label{eq:Rbounds}
 \norm{R_s}\le\frac1{1-s}\le2,\qquad \norm{R_s-I}=\norm{sBR_s}\le\frac{s}{1-s}\le 2s,\qquad \norm{\partial_sR_s}=\norm{BR_s^2}\le 4 .
\end{equation}

\subsection{Oracles and losses}\label{sec:oracles}
\begin{definition}[Oracle classes]\label{def:classes}
Let $A>0$. A \emph{score oracle} is a jointly Borel map $F:[0,\frac12]\times\R^d\to\R^d$. Its residual is $e_s(y)=F(s,y)-R_sy$.
\begin{enumerate}
\item $\Fint(B)$ is the set of score oracles with $\mathcal R(F)\le d^{-2A}$, see \eqref{eq:risk}.
\item $\Fpt(B)$ is the set of score oracles with $\E\norm{e_s(Y_s)}^2\le d^{-2A}$ for every $s\in[0,\frac12]$.
\item A \emph{noise oracle} is a jointly Borel map $N(s,y)$ that approximates $\E[G\mid Y_s=y]=\sqrt{1-2s}\,R_sy$. Its integrated excess loss is $2\int_0^{1/2}\E\norm{N(s,Y_s)-\sqrt{1-2s}R_sY_s}^2ds$, and the classes $\mathcal N^{\mathrm{int}}_A(B)\supset\mathcal N^{\mathrm{pt}}_A(B)$ are defined as in (1) and (2).
\item Let $Z_t=(1-t)G+tX$ for $t\in[0,1]$, and $U_t(z)=\E[X-G\mid Z_t=z]$. A \emph{velocity oracle} is a jointly Borel map $V:[0,1]\times\R^d\to\R^d$ that approximates $U_t(z)$. Its excess loss is $\int_0^1\E\norm{V(t,Z_t)-U_t(Z_t)}^2dt$, and the classes $\mathcal V^{\mathrm{int}}_A(B)\supset\mathcal V^{\mathrm{pt}}_A(B)$ are defined as in (1) and (2).
\end{enumerate}
\end{definition}
The identity $\E[G\mid Y_s=y]=\sqrt{1-2s}\,R_sy$ is Gaussian regression: $\operatorname{Cov}(G,Y_s)=\sqrt{1-2s}\,I$. The exact score oracle $F(s,y)=R_sy$ belongs to every class. For the velocity, put $r(t)=(t^2+(1-t)^2)^{1/2}$ and let $\theta(t)\in[0,\pi/2]$ satisfy $\cos\theta=(1-t)/r$ and $\sin\theta=t/r$. Then $Z_t=r(t)\,Y_{s(t)}$ with
\begin{equation}\label{eq:st}
 s(t)=\tfrac12\sin^2\theta(t)=\frac{t^2}{2(t^2+(1-t)^2)} ,
\end{equation}
which increases from $0$ to $\frac12$ on $[0,1]$.

\subsection{Samplers and rounds}
\begin{definition}[Samplers]\label{def:sampler}
Let $T\ge0$ and $Q\ge0$ be integers. A \emph{sampler with $T$ rounds and budget $Q$} consists of a probability space $(\Omega_0,\Prob_0)$ of private randomness, Borel maps that assign to $\omega\in\Omega_0$ and to the replies $a_1,\dots,a_{t-1}$ of the earlier rounds a finite list of queries for round $t$ ($1\le t\le T$), and a Borel output map $\hat X=\Psi(\omega,a_1,\dots,a_T)\in\R^d$. A score or noise query is a pair $(s,y)\in[0,\frac12]\times\R^d$, a velocity query a pair $(t,z)\in[0,1]\times\R^d$. The total number of queries is at most $Q$ for every $\omega$ and every sequence of replies. Lists of variable length carry the Borel structure of the disjoint union of finite products.
\end{definition}
Given an oracle, the replies of round $t$ are the values of the oracle at the queries of round $t$, and the run of the sampler is defined recursively. We write $\mathcal L_{S,F}(\hat X)$ for the law of the output of sampler $S$ with oracle $F$. For a map $\mathcal C$ that assigns to each $B$ a class $\mathcal C(B)$ of oracles, the worst-case error of $S$ and the minimax number of rounds are
\begin{align*}
 \mathrm{err}(S;\mathcal C)&=\sup_{0\preceq B\preceq I}\ \sup_{F\in\mathcal C(B)}\TV\big(\mathcal L_{S,F}(\hat X),\N(0,C_B)\big),\\
 T_\tau(d,Q;\mathcal C)&=\min\{T:\ \text{some sampler with $T$ rounds and budget $Q$ has } \mathrm{err}(S;\mathcal C)\le\tau\}.
\end{align*}

\subsection{Elementary facts}
\begin{lemma}\label{lem:gauss}
\begin{enumerate}
\item For $\mu_1,\mu_2\in\R^d$ and $\sigma>0$, $\TV(\N(\mu_1,\sigma^2I),\N(\mu_2,\sigma^2I))\le\norm{\mu_1-\mu_2}/(\sigma\sqrt{2\pi})$.
\item If $Y\sim\N(0,\Sigma)$ with $\Sigma\preceq I$, then $\E\norm{Y}^2\le d$ and $\E\norm Y^4\le d(d+2)$.
\item If $g\sim\N(0,I_d)$, then $\Prob(\norm g>2\sqrt d)\le e^{-0.8d}$.
\item If $S,C$ are commuting positive definite matrices with eigenvalue ratios $\rho_i$ of $S$ to $C$ in $[\frac12,\infty)$, then $\KL(\N(0,S)\,\|\,\N(0,C))\le\frac12\sum_i(\rho_i-1)^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The distance equals $\Prob(\abs{W}\le\norm{\mu_1-\mu_2}/(2\sigma))$ for $W\sim\N(0,1)$, and the density of $W$ is at most $(2\pi)^{-1/2}$. (2) $\E\norm Y^2=\tr\Sigma\le d$ and $\E\norm Y^4=(\tr\Sigma)^2+2\tr\Sigma^2\le d^2+2d$. (3) For $0<u<\frac12$, $\Prob(\norm g^2\ge 4d)\le(1-2u)^{-d/2}e^{-4ud}$; at $u=3/8$ this is $(4e^{-3})^{d/2}=e^{-d(3-\log4)/2}\le e^{-0.8d}$. (4) The divergence is $\frac12\sum_i(\rho_i-1-\log\rho_i)$, and $f(\rho)=(\rho-1)^2-(\rho-1-\log\rho)$ has $f(1)=0$ and $f'(\rho)=(2\rho-1)(\rho-1)/\rho$, so $f\ge0$ on $[\frac12,\infty)$.
\end{proof}

\begin{lemma}[Chi-square tails]\label{lem:chi2}
If $W\sim\chi^2_n$ and $0<x<1$, then $\Prob(\abs{W/n-1}\ge x)\le 2e^{-nx^2/8}$.
\end{lemma}
\begin{proof}
For $0<u<\frac12$, Markov's inequality gives $\Prob(W\ge n(1+x))\le(1-2u)^{-n/2}e^{-un(1+x)}$. The choice $u=x/(2(1+x))$ gives $\exp(-\frac n2(x-\log(1+x)))$. Similarly $\Prob(W\le n(1-x))\le(1+2u)^{-n/2}e^{un(1-x)}$, and $u=x/(2(1-x))$ gives $\exp(-\frac n2(-x-\log(1-x)))$. On $[0,1]$, $x-\log(1+x)-x^2/4$ vanishes at $0$ and has derivative $x(1-x)/(2(1+x))\ge0$, and $-x-\log(1-x)=\sum_{j\ge2}x^j/j\ge x^2/2$. Both exponents are therefore at most $-nx^2/8$.
\end{proof}

\begin{lemma}[Gram matrices of Gaussian columns]\label{lem:gram}
Let $g_1,\dots,g_P$ be independent $\N(0,I_d)$ vectors, let the coordinates be partitioned into blocks $I_0,\dots,I_L$ of sizes $n_i\ge n$, and let $G_i$ be the $n_i\times P$ matrix of the rows of $[g_1,\dots,g_P]$ in block $I_i$. For $0<\epsilon<1$,
\[
 \Prob\Big(\max_i\norm{G_i^\top G_i/n_i-I_P}>\epsilon\Big)\le 2(L+1)\,9^P e^{-n\epsilon^2/32}.
\]
\end{lemma}
\begin{proof}
Fix $i$ and put $M=G_i^\top G_i/n_i-I_P$. For a unit vector $v$, $G_iv\sim\N(0,I_{n_i})$, so $v^\top Mv=\norm{G_iv}^2/n_i-1$ and $\Prob(\abs{v^\top Mv}>\epsilon/2)\le 2e^{-n\epsilon^2/32}$ by \cref{lem:chi2}. Let $\mathcal M$ be a maximal $\frac14$-separated subset of the unit sphere of $\R^P$; disjoint balls give $\abs{\mathcal M}\le 9^P$, and $\mathcal M$ is a $\frac14$-net. If $\norm v=1$ attains $\norm M=\abs{v^\top Mv}$ and $u\in\mathcal M$ has $\norm{u-v}\le\frac14$, then $\abs{v^\top Mv-u^\top Mu}=\abs{(v-u)^\top M(v+u)}\le\frac12\norm M$, so $\norm M\le 2\max_{u\in\mathcal M}\abs{u^\top Mu}$. A union bound over $\mathcal M$ and the blocks completes the proof.
\end{proof}

\section{Main results}\label{sec:results}

\begin{theorem}\label{thm:main}
Let $d\ge2$ and $0<\beta<1$.
\begin{enumerate}
\item[(a)] \emph{Exact scores.} Let $m=\lceil\frac12\log_2d\rceil$. There is a sampler with one round and $m$ queries such that, for every $0\preceq B\preceq I$ and the exact oracle $F(s,y)=R_sy$, the output has total variation at most $0.8\,d^{-1/2}$ from $\N(0,C)$.
\item[(b)] \emph{Lower bound.} Let $A>0$ and put
\begin{gather*}
 \gamma=\tfrac{1-\beta}{8},\quad \epsilon=d^{-\gamma},\quad L=\lceil\log d\rceil,\quad n=\lfloor d/(L+1)\rfloor,\quad P=\lfloor d^\beta\rfloor+1,\quad K=2+\tfrac{4(A+3)}{\gamma},\\
 k_{\max}=\min\Big\{\tfrac L2,\ \frac{\gamma\log d/2-\log 4}{\log(8e)}\Big\},\qquad T_*(d)=\Big\lfloor\frac{\log(k_{\max}/2)}{\log K}\Big\rfloor ,\\
 \delta_d=2(L+1)(1+9^P)e^{-n\epsilon^2/32},\qquad \alpha_d=d^{-2A-5}+(d+1)\sqrt{2(L+1)}\,e^{-n\epsilon^2/16}.
\end{gather*}
Suppose that $\epsilon\le\frac12$, $2P\le d$, $\alpha_d\le d^{-2A}$ and $k_{\max}\ge2$; this holds for all $d\ge d_0(A,\beta)$. Then every sampler with budget $\lfloor d^\beta\rfloor$ and at most $T_*(d)$ rounds satisfies $\mathrm{err}(S;\Fpt)\ge1-\delta_d$. The worst case is attained with a public spectrum $\{i/L:0\le i\le L\}$ of $B$. Moreover $\delta_d\to0$ and $T_*(d)=\log\log d/\log K+O_{A,\beta}(1)$.
\item[(b$'$)] \emph{Upper bound.} Let $A\ge 11$. There is a sampler with $\lceil\log_2(\frac34\log d)\rceil$ rounds and fewer than $18\log d$ queries such that, for all $d\ge134$,
\[
 \mathrm{err}(S;\Fint)\le \varepsilon_d:=2.5\,d^{-1/50}\log d+10(\log d)^{-3/2}d^{-0.008}+1620(\log d)^2d^{21.52-2A}+2e^{-0.8d}.
\]
\item[(c)] \emph{Noise and velocity prediction.} Part (b) holds with $\Fpt$ replaced by $\mathcal N^{\mathrm{pt}}_A$ or by $\mathcal V^{\mathrm{pt}}_A$, with the same $T_*(d)$ and $\delta_d$. Part (b$'$) holds with $\Fint$ replaced by $\mathcal N^{\mathrm{int}}_A$ or by $\mathcal V^{\mathrm{int}}_A$, with the same numbers of rounds and queries, and with the constant $1620$ in $\varepsilon_d$ replaced by $1944$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:rounds}
Let $0<\beta<1$, $0<\tau<1$ and $A\ge11$, and let $\mathcal C$ be any of $\Fpt$, $\Fint$, $\mathcal N^{\mathrm{pt}}_A$, $\mathcal N^{\mathrm{int}}_A$, $\mathcal V^{\mathrm{pt}}_A$, $\mathcal V^{\mathrm{int}}_A$. For $d\ge d_1(A,\beta,\tau)$,
\[
 T_*(d)+1\le T_\tau(d,\lfloor d^\beta\rfloor;\mathcal C)\le\Big\lceil\log_2\big(\tfrac34\log d\big)\Big\rceil,
\]
so $T_\tau(d,\lfloor d^\beta\rfloor;\mathcal C)=\Theta_{A,\beta}(\log\log d)$. For the exact oracle the minimax number of rounds is $1$.
\end{corollary}
\begin{proof}
For large $d$, $1-\delta_d>\tau$, $\varepsilon_d\le\tau$, $18\log d\le\lfloor d^\beta\rfloor$ and $\frac12\log_2d\le d^\beta$. The pointwise classes are contained in the integrated ones. A sampler without queries does not use its oracle, so part (b) with $T_*(d)\ge0$ shows that it fails also for the exact oracle; part (a) gives one round.
\end{proof}

\begin{remark}[Size of the constants]\label{rem:constants}
\Cref{thm:main} is a statement about very large $d$. The following table gives the smallest $\log d$ at which $T_*(d)\ge1$, that is, at which part (b) proves that two rounds are necessary, and at which $T_*(d)\ge2$ (\cref{sec:numerics}).
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
$A$, $\beta$ & $K$ & $\log d$ for $T_*\ge1$ & $\log d$ for $T_*\ge2$\\
\midrule
$A=1$, $\beta=0.1$ & 144 & $1.6\cdot10^4$ & $2.3\cdot10^6$\\
$A=1$, $\beta=0.5$ & 258 & $5.1\cdot10^4$ & $1.3\cdot10^7$\\
$A=11$, $\beta=0.5$ & 898 & $1.8\cdot10^5$ & $1.6\cdot10^8$\\
$A=11$, $\beta=0.9$ & 4482 & $4.4\cdot10^6$ & $2.0\cdot10^{10}$\\
\bottomrule
\end{tabular}
\end{center}
The bound $\varepsilon_d$ of part (b$'$) at $A=11$ equals $0.34$ at $\log d=400$, $0.047$ at $\log d=510$ and $5.3\cdot10^{-6}$ at $\log d=1000$. Its slowest term asymptotically is $d^{-0.008}$, which comes from the margin $\frac34\log\frac{63}{32}-\frac12=0.00805$ of the final step. We have not tried to optimise the constants.
\end{remark}

\begin{remark}[The exponent $11$]\label{rem:A}
The proof of part (b$'$) works for every $A>10.58$: replace the threshold $d^{-21/2}$ for a good reply in \cref{sec:upper} by $d^{-\theta_0}$ with $10.3146<\theta_0<A-0.26$. The lower bound holds for every $A>0$, so the round complexity is $\Theta(\log\log d)$ for every fixed $A>10.58$ and is at least of order $\log\log d$ for every fixed $A>0$. We do not know the answer for $A\le 10.58$.
\end{remark}

We turn to smooth oracles. For $0<\eta\le\frac18$ let $\cS_{A,\eta}(B)$ be the set of score oracles $F\in\Fint(B)$ such that $F(s,\cdot)\in C^2(\R^d)$ for every $s$ and
\begin{equation}\label{eq:smoothclass}
 \sup_{s,y}\norm{D_ye_s(y)}\le\eta,\qquad \sup_{s,y}\norm{D_y^2e_s(y)}\le d^{-1/2}.
\end{equation}

\begin{theorem}\label{thm:smooth}
Let $0<\beta<1$, $A\ge11$ and $0<\tau<1$, and put $u=\log(1/\eta)$. There are constants $c,C>0$ depending only on $A$ and $\beta$, and $d_0$ depending only on $A,\beta,\tau$ (and on two fixed cutoff functions chosen once and for all in \cref{sec:smooth-construction}), such that for $d\ge d_0$ and every $\eta\in(0,\frac18]$, which may depend on $d$,
\[
 c\Big(1+\logp\frac{\log d}{1+u}\Big)\le T_\tau(d,\lfloor d^\beta\rfloor;\cS_{A,\eta})\le C\Big(1+\logp\frac{\log d}{1+u}\Big).
\]
The upper bound is attained with at most $50\log d$ queries. The lower bound holds for every fixed $A>0$, with oracles $F(s,\cdot)=\nabla U_s$ for even potentials $U_s\in C^\infty(\R^d)$, with $\E\norm{e_s(Y_s)}^2\le d^{-2A}$ at every level, and with $B$ having the public spectrum $\{\frac14+\frac{i}{2L}:0\le i\le L\}$.
\end{theorem}

\begin{proposition}\label{prop:lip}
Fix $\kappa>0$, and let $r=\lfloor1/(2\kappa)\rfloor+1$ and $m=\lceil20\log d\rceil$. There is a sampler with $r$ rounds and $4r(m+1)$ queries whose worst-case total variation tends to zero as $d\to\infty$, over all $0\preceq B\preceq I$ and all score oracles with $\mathcal R(F)\le d^{-22}$ for which $y\mapsto e_s(y)$ is $d^{-\kappa}$-Lipschitz for every $s$.
\end{proposition}

\begin{remark}
In \cref{thm:smooth} the cutoff between the two regimes of the upper bound is at $\eta_0=e^{-239}$ (\cref{sec:smooth-upper}). For $\eta>\eta_0$ the upper bound is that of \cref{thm:main}(b$'$). For example, $\eta=\exp(-(\log d)^\alpha)$ with fixed $\alpha<1$ gives order $\log\log d$ rounds, $\eta=d^{-1/\log\log d}$ gives order $\log\log\log d$, and $\eta=d^{-\kappa}$ gives a bounded number.
\end{remark}

\section{Deferred exposure and extrapolation}\label{sec:tools}

\subsection{Rotation-equivariant oracles}
Let $\Lambda$ be a fixed real diagonal $d\times d$ matrix and let $O$ be Haar distributed on the orthogonal group $O(d)$, independent of the private randomness of the sampler. We consider oracles of the form
\begin{equation}\label{eq:equivariant}
 F(s,y)=O\,\phi(s,O^\top y),
\end{equation}
where $\phi$ is a Borel map that may depend on $\Lambda$ and on public parameters, but not on $O$. All oracles used in our lower bounds have this form, with $B=O\Lambda O^\top$.

We use the following property of Haar measure. Let $E\subset\R^d$ be a subspace and $T:E\to\R^d$ a linear isometry, and put $W=TE$. Conditionally on $O|_E=T$, the restriction $O|_{E^\perp}$ is uniformly distributed on the isometries $E^\perp\to W^\perp$. Consequently, for a unit vector $w\in W^\perp$ the vector $O^\top w$ is uniform on the unit sphere of $E^\perp$; for a unit vector $v\in E^\perp$ the vector $Ov$ is uniform on the unit sphere of $W^\perp$; and after conditioning also on $Ov$, the restriction to $(E+\spn v)^\perp$ is again uniform. These facts follow from the invariance of Haar measure under $O\mapsto UOV$ with orthogonal $U$ fixing $W$ pointwise and $V$ fixing $E$ pointwise. They remain true when $E$, $T$, $v$ and $w$ are measurable functions of data that are conditionally independent of the unrevealed part of $O$, which is how they are used below. The same facts are used in \cite[Section 5.3]{chewi2024query} and \cite[proof of Lemma 9.2]{openai2026subpoly}.

\begin{lemma}[Deferred exposure for batches]\label{lem:exposure}
Let the oracle have the form \eqref{eq:equivariant}, and consider a sampler with any number of rounds and at most $Q$ queries in total, where $2Q+1\le d$. On a probability space enlarged by randomness independent of $O$ and of the private randomness, there are random vectors $g_1,\dots,g_{Q+1}\in\R^d$ with the following properties.
\begin{enumerate}
\item $g_1,\dots,g_{Q+1}$ are independent with law $\N(0,I_d)$. They need not be independent of $O$.
\item For every query $(s,y)$ of round $t$, the vector $O^\top y$ lies in the span of $g_1,\dots,g_{Q+1}$ and of the vectors $\phi(s',O^\top y')$ over the queries $(s',y')$ of the rounds before $t$.
\item $O^\top\hat X$ lies in the span of $g_1,\dots,g_{Q+1}$ and of the vectors $\phi(s',O^\top y')$ over all queries $(s',y')$.
\end{enumerate}
The joint law of $O$, the private randomness, the queries, the replies and the output is unchanged.
\end{lemma}

\begin{proof}
Fix the private randomness; the general case follows by integrating over it, since all constructions below are measurable. Order the operations of the run as follows: the queries of round $1$ in their list order, then the replies of round $1$, then the queries of round $2$, and so on, and finally the output. This order is allowed because every query of round $t$ is a function of the replies of the rounds before $t$.

We maintain a subspace $E\subset\R^d$ (the exposed part of the eigenframe), the isometry $O|_E$, and a $\sigma$-field $\mathcal H$ generated by $O|_E$ and by the auxiliary variables drawn so far. Initially $E=\{0\}$. The invariant is:
\begin{enumerate}
\item[(I1)] conditionally on $\mathcal H$, the restriction of $O$ to $E^\perp$ is uniform on the isometries $E^\perp\to W^\perp$, where $W=OE$;
\item[(I2)] every query, reply and innovation processed so far is $\mathcal H$-measurable, the preimages $O^\top y$ of the processed queries lie in $E$, and $E$ is contained in the span of the innovations introduced so far and of the vectors $\phi(s',O^\top y')$ of the processed replies.
\end{enumerate}

\emph{Query step.} Let $(s,y)$ be the next query. By (I2) it is $\mathcal H$-measurable. Write $y=y_W+y_\perp$ with $y_W\in W$ and $y_\perp\in W^\perp$. If $y_\perp\ne0$, put $w=y_\perp/\norm{y_\perp}$ and $v=O^\top w\in E^\perp$. By (I1), $v$ is uniform on the unit sphere of $E^\perp$ given $\mathcal H$. Draw $h\sim\N(0,\Pi_E)$, a standard Gaussian vector in $E$, and $\rho$ distributed as the norm of a standard Gaussian vector in $\R^{d-\dim E}$, independent of each other and of everything else, and set $g=h+\rho v$. Since $\rho v$ is a standard Gaussian vector in $E^\perp$ independent of $h$, the conditional law of $g$ given $\mathcal H$ is $\N(0,I_d)$. Replace $E$ by $E+\spn v$ and $\mathcal H$ by $\mathcal H\vee\sigma(h,\rho,v)$. The new $\sigma$-field reveals $O$ on the new $E$ and nothing else about $O$, because $h$ and $\rho$ are independent of $O$; so (I1) persists by the Haar property above. Now $O^\top y=(O|_E)^{-1}y_W+\norm{y_\perp}v$ lies in the new $E$, and $v=(g-h)/\rho$ lies in the old $E$ plus $\spn g$, because $\rho>0$ almost surely. Hence (I2) persists with the new innovation $g$. If $y_\perp=0$, draw $g\sim\N(0,I_d)$ independent of everything and leave $E$ unchanged.

\emph{Reply step.} Let $(s,y)$ be a query of the current round whose reply is due, and $u=O^\top y\in E$. The vector $\phi(s,u)$ is $\mathcal H$-measurable. Write $\phi(s,u)=\Pi_E\phi(s,u)+\psi$ with $\psi\in E^\perp$. If $\psi\ne0$, the unit vector $v'=\psi/\norm\psi$ is $\mathcal H$-measurable and $w'=Ov'$ is uniform on the unit sphere of $W^\perp$ given $\mathcal H$. Replace $E$ by $E+\spn v'$ and $\mathcal H$ by $\mathcal H\vee\sigma(w')$; (I1) persists. The reply $F(s,y)=O\,\Pi_E\phi(s,u)+\norm\psi w'$ is now $\mathcal H$-measurable, and $v'$ lies in the span of the old $E$ and $\phi(s,u)$, so (I2) persists.

\emph{Output step.} After the last reply, $\hat X$ is $\mathcal H$-measurable. Treat it as a query without reply. If fewer than $Q$ queries were made, first draw independent $\N(0,I_d)$ vectors so that the output receives the index $Q+1$.

Each step enlarges $\dim E$ by at most one. Before the output step $\dim E\le 2Q\le d-1$, so $d-\dim E\ge1$ whenever a radius $\rho$ is drawn. Each innovation has conditional law $\N(0,I_d)$ given a $\sigma$-field that contains all earlier innovations, so the innovations are independent. Properties (2) and (3) follow from (I2), since the queries of round $t$ are processed before any reply of round $t$. Finally, every new variable is a measurable function of $O$ and of independent auxiliary draws, and $O$ is never altered, so the joint law of the original variables is unchanged. Measurable choices of bases and projections are obtained by Gram--Schmidt orthogonalisation in the order of appearance.
\end{proof}

\begin{definition}[Degree]\label{def:degree}
Let $g_1,\dots,g_P$ be as in \cref{lem:exposure} with $P=Q+1$. A random vector $u\in\R^d$ has \emph{degree at most $m$} if $u=\sum_{l=1}^Pp_l(\Lambda)g_l$ for real polynomials $p_l$ of degree at most $m$, whose coefficients may be arbitrary random variables. For such $u$ we write $H_u(x)=\sum_lp_l(x)^2$; this depends on the chosen representation, and every statement below holds for every representation.
\end{definition}

Vectors of degree at most $m$ form a linear space, the $g_l$ have degree $0$, and $\Lambda^ru$ has degree at most $m+r$ if $u$ has degree at most $m$. The polynomial $H_u$ has degree at most $2m$ and is nonnegative on $\R$.

\subsection{Energy gates}
In the lower bounds, $\Lambda$ has $L+1$ distinct eigenvalues $\lambda_0,\dots,\lambda_L$ on coordinate blocks $I_0,\dots,I_L$ of sizes $n_i\ge n$, and $\Pi_i^\Lambda$ is the coordinate projection onto block $I_i$. Let $\mathcal G_\epsilon$ be the event of \cref{lem:gram} for the vectors $g_1,\dots,g_P$ of \cref{lem:exposure}:
\[
 \mathcal G_\epsilon=\{\norm{G_i^\top G_i/n_i-I_P}\le\epsilon\ \text{for all } i\}.
\]

\begin{lemma}[From an energy gate to a polynomial]\label{lem:gate}
On $\mathcal G_\epsilon$, every $u=\sum_lp_l(\Lambda)g_l$ satisfies
\[
 (1-\epsilon)H_u(\lambda_i)\le\norm{\Pi_i^\Lambda u}^2/n_i\le(1+\epsilon)H_u(\lambda_i)\qquad(0\le i\le L).
\]
If in addition $0<\epsilon\le\frac12$, $\lambda_i\in[0,1]$, $s\in[0,\frac12]$ and $\abs{\norm{\Pi_i^\Lambda u}^2/n_i-(1-s\lambda_i)}\le\epsilon$ for all $i$, then $\abs{H_u(\lambda_i)-(1-s\lambda_i)}\le4\epsilon$ for all $i$.
\end{lemma}
\begin{proof}
The rows of $\Pi^\Lambda_iu$ in block $I_i$ form the vector $G_iv_i$ with $v_i=(p_1(\lambda_i),\dots,p_P(\lambda_i))$, and $\norm{v_i}^2=H_u(\lambda_i)$. This gives the first claim. For the second, write $a=\norm{\Pi_i^\Lambda u}^2/n_i$, $t=1-s\lambda_i\in[\frac12,1]$ and $H=H_u(\lambda_i)$. Then $H\le(t+\epsilon)/(1-\epsilon)$ and $H\ge(t-\epsilon)/(1+\epsilon)$, so $H-t\le\epsilon(1+t)/(1-\epsilon)\le4\epsilon$ and $t-H\le\epsilon(1+t)/(1+\epsilon)\le2\epsilon$.
\end{proof}

\subsection{Extrapolation through the zero of \texorpdfstring{$1-sx$}{1-sx}}
\begin{lemma}\label{lem:extrap}
Let $L\ge2$, $1\le k\le L/2$, $0<s\le\frac12$ and $\epsilon'>0$. Let $H$ be a real polynomial with $H(x)\ge0$ for all real $x$, such that $D(x)=H(x)-(1-sx)$ has degree at most $k$ and $\abs{D(i/L)}\le\epsilon'$ for $0\le i\le L$. Then $1\le\epsilon'(8e/s)^k$.
\end{lemma}
\begin{proof}
Let $x_j=\lfloor jL/k\rfloor/L$ for $0\le j\le k$. Since $\lfloor (j+1)L/k\rfloor-\lfloor jL/k\rfloor$ is an integer larger than $L/k-1$ and $L/k\ge2$, consecutive nodes differ by at least $(L/k-1)/L\ge1/(2k)$, so $\abs{x_j-x_h}\ge\abs{j-h}/(2k)$. Let $X=2/s\ge4$. By Lagrange interpolation,
\[
 \abs{D(X)}\le\sum_{j=0}^k\abs{D(x_j)}\prod_{h\ne j}\frac{\abs{X-x_h}}{\abs{x_j-x_h}}\le\epsilon'X^k\sum_{j=0}^k\frac{(2k)^k}{j!\,(k-j)!}=\epsilon'\Big(\frac2s\Big)^k\frac{(4k)^k}{k!}\le\epsilon'\Big(\frac{8e}{s}\Big)^k,
\]
using $0\le x_h\le1<X$ and $k^k/k!\le e^k$. On the other hand $D(X)=H(2/s)+1\ge1$.
\end{proof}

\section{Proof of the lower bound}\label{sec:lower}

Throughout this section $A>0$ and $0<\beta<1$ are fixed, and $\gamma,\epsilon,L,n,P,K,k_{\max},\delta_d,\alpha_d$ are as in \cref{thm:main}(b). We assume $\epsilon\le\frac12$, $2P\le d$, $\alpha_d\le d^{-2A}$ and $k_{\max}\ge2$.

\subsection{The hard family}
Let $\Lambda$ be diagonal with the eigenvalue $\lambda_i=i/L$ on a block $I_i$ of $n_i\in\{\lfloor d/(L+1)\rfloor,\lceil d/(L+1)\rceil\}$ coordinates, $0\le i\le L$, the blocks forming a fixed partition of $\{1,\dots,d\}$. For $O\in O(d)$ put $B_O=O\Lambda O^\top$ and $\Pi_i=O\Pi_i^\Lambda O^\top$. For $s\in(0,\frac12]$ let
\[
 r(s)=\Big\lceil\frac{(A+3)\log d}{\log(1/s)}\Big\rceil,
\]
and call $(s,y)$ \emph{accepted} if
\begin{equation}\label{eq:gate}
 \Big|\frac{\norm{\Pi_iy}^2}{n_i}-(1-s\lambda_i)\Big|\le\epsilon\qquad\text{for all }0\le i\le L.
\end{equation}
The oracle is
\[
 F_O(s,y)=\begin{cases}\sum_{j=0}^{r(s)}(sB_O)^jy & \text{if } s>0 \text{ and } (s,y) \text{ is accepted},\\ y&\text{otherwise.}\end{cases}
\]
It is jointly Borel, it depends only on $B_O$ and on public parameters, and it has the form \eqref{eq:equivariant} with $\phi(s,u)=\sum_{j\le r(s)}(s\Lambda)^ju$ if $(s,u)$ passes the gate \eqref{eq:gate} with $\Pi^\Lambda_i$ in place of $\Pi_i$, and $\phi(s,u)=u$ otherwise.

\begin{lemma}[Accuracy at every level]\label{lem:accuracy}
For every $O$ and every $s\in[0,\frac12]$, $\E\norm{F_O(s,Y_s)-R_sY_s}^2\le4s^2\alpha_d\le d^{-2A}$. In particular $F_O\in\Fpt(B_O)$.
\end{lemma}
\begin{proof}
At $s=0$ the reply $y=R_0y$ is exact. Let $s>0$ and $e(y)=F_O(s,y)-R_sy$. If $(s,y)$ is rejected, $\norm{e(y)}=\norm{(R_s-I)y}\le2s\norm y$ by \eqref{eq:Rbounds}. If it is accepted, $e(y)=-\sum_{j>r(s)}(sB_O)^jy$ and $\norm{e(y)}\le s^{r(s)+1}\norm y/(1-s)\le 2s\,d^{-A-3}\norm y$, because $r(s)\log(1/s)\ge(A+3)\log d$. In the eigenbasis of $B_O$, $\norm{\Pi_iY_s}^2/n_i=(1-s\lambda_i)W_i/n_i$ with $W_i\sim\chi^2_{n_i}$, and $1-s\lambda_i\le1$; by \cref{lem:chi2} the probability $p$ that $(s,Y_s)$ is rejected is at most $2(L+1)e^{-n\epsilon^2/8}$. By \cref{lem:gauss}(2) and the Cauchy--Schwarz inequality,
\[
 \E\norm{e(Y_s)}^2\le4s^2\big(d^{-2A-6}\E\norm{Y_s}^2+(\E\norm{Y_s}^4)^{1/2}p^{1/2}\big)\le4s^2\alpha_d .\qedhere
\]
\end{proof}

\subsection{Degree growth}
Fix a sampler $S$ with budget $Q=\lfloor d^\beta\rfloor$ and $T$ rounds, and run it with the oracle $F_O$ for Haar-distributed $O$. Apply \cref{lem:exposure}; here $P=Q+1$ and $2Q+1\le d$. Define $m_0=0$ and, for $t\ge1$,
\[
 m_t=m_{t-1}+\max\{r(s)\mathbf 1[(s,y)\text{ accepted and } s>0]:\ (s,y)\text{ a query of round } t\},
\]
with the maximum of an empty set equal to $0$.

\begin{lemma}\label{lem:degree}
For every $t$, the preimages $O^\top y$ of the queries of round $t$ have degree at most $m_{t-1}$, and $O^\top\hat X$ has degree at most $m_T$. Moreover, on the event $\mathcal G_\epsilon$, if $m_{t-1}+1\le K^{t-1}$ and $2K^{t-1}\le k_{\max}$, then $m_t+1\le K(m_{t-1}+1)$; hence $m_t+1\le K^t$ for every $t\le T$ when $2K^{T}\le k_{\max}$.
\end{lemma}
\begin{proof}
The first claims follow from \cref{lem:exposure} by induction on $t$: if $u=O^\top y$ has degree at most $m_{t-1}$, then $\phi(s,u)$ is either $u$ or $\sum_{j\le r(s)}s^j\Lambda^ju$, of degree at most $m_{t-1}+r(s)$, and in the second case $(s,y)$ is accepted. The vectors $\phi(s',O^\top y')$ of the rounds before $t$ therefore have degree at most $m_{t-1}$, and so do the queries of round $t$ by \cref{lem:exposure}(2). The output is treated in the same way with \cref{lem:exposure}(3).

Now assume $\mathcal G_\epsilon$ and $m_{t-1}+1\le K^{t-1}$, and let $(s,y)$ be an accepted query of round $t$ with $s>0$. Write $u=O^\top y=\sum_lp_l(\Lambda)g_l$ with $\deg p_l\le m_{t-1}$ and put $k=\max\{1,2m_{t-1}\}$. Then $k\le 2K^{t-1}\le k_{\max}$. The gate \eqref{eq:gate} for $y$ is the gate for $u$ with the projections $\Pi_i^\Lambda$. By \cref{lem:gate}, $\abs{H_u(\lambda_i)-(1-s\lambda_i)}\le4\epsilon$ for all $i$, and $H_u-(1-sx)$ has degree at most $k$. Since $k\le L/2$, \cref{lem:extrap} gives $1\le4\epsilon(8e/s)^k$. Since $k\log(8e)\le\gamma\log d/2-\log4$,
\[
 1\le4d^{-\gamma}\cdot\tfrac14d^{\gamma/2}s^{-k},\qquad\text{so}\qquad \log(1/s)\ge\frac{\gamma\log d}{2k}.
\]
Therefore $r(s)\le1+2(A+3)k/\gamma$, and
\[
 m_t+1\le m_{t-1}+2+\frac{2(A+3)}{\gamma}\max\{1,2m_{t-1}\}\le\Big(2+\frac{4(A+3)}{\gamma}\Big)(m_{t-1}+1)=K(m_{t-1}+1).
\]
Induction gives the last claim.
\end{proof}

\subsection{Conclusion of the proof}
\begin{proof}[Proof of \cref{thm:main}(b)]
Let $T\le T_*(d)$, so $2K^T\le k_{\max}$. Let $\mathcal A_O$ be the set of $x\in\R^d$ with $\abs{\norm{\Pi_ix}^2/n_i-(1-\lambda_i/2)}\le\epsilon$ for all $i$, that is, the gate \eqref{eq:gate} at $s=\frac12$. Under the target $\N(0,C_{B_O})=P_{1/2}$, \cref{lem:chi2} gives $\N(0,C_{B_O})(\mathcal A_O^c)\le2(L+1)e^{-n\epsilon^2/8}$.

On $\mathcal G_\epsilon$ the output does not lie in $\mathcal A_O$. Indeed, $u=O^\top\hat X$ has degree at most $m_T$ with $m_T+1\le K^T$ by \cref{lem:degree}, and $k=\max\{1,2m_T\}\le 2K^T\le k_{\max}$. If $\hat X\in\mathcal A_O$, \cref{lem:gate,lem:extrap} applied with $s=\frac12$ give, exactly as in the proof of \cref{lem:degree}, $\log2\ge\gamma\log d/(2k)$. But $k\log(8e)<\gamma\log d/2$ and $\log 2<\log(8e)$, a contradiction. By \cref{lem:gram}, $\Prob(\hat X\in\mathcal A_O)\le\Prob(\mathcal G_\epsilon^c)\le2(L+1)9^Pe^{-n\epsilon^2/32}$.

For fixed $O$ let $\mu_O$ be the output law of $S$ with the oracle $F_O$. By \cref{lem:exposure} the joint law of $O$ and the output is the original one, so $O\mapsto\mu_O(\mathcal A_O)$ is a version of $\Prob(\hat X\in\mathcal A_O\mid O)$ and
\[
 \int\TV(\mu_O,\N(0,C_{B_O}))\,dO\ge\int\big(\N(0,C_{B_O})(\mathcal A_O)-\mu_O(\mathcal A_O)\big)\,dO\ge1-\delta_d .
\]
Hence some $O$ satisfies $\TV(\mu_O,\N(0,C_{B_O}))\ge1-\delta_d$, and $F_O\in\Fpt(B_O)$ by \cref{lem:accuracy}. The oracle family does not depend on the sampler.

The conditions on $d$ hold for large $d$: $n\epsilon^2\ge(d/(L+1)-1)d^{-2\gamma}$ grows like $d^{1-2\gamma}/\log d$, while $\log(9^P)$ grows like $d^\beta$ and $1-2\gamma=(3+\beta)/4>\beta$. This also shows $\delta_d\to0$ and $\alpha_d\le d^{-2A}$ eventually. Finally, for large $d$ the minimum in $k_{\max}$ is the second term, so $T_*(d)=\log\log d/\log K+O_{A,\beta}(1)$.
\end{proof}

\section{Proof of the upper bounds}\label{sec:upper}

\subsection{A quadrature for the square root}
Let $\nu$ be the measure $\pi^{-1}\sqrt{(1-t)/t}\,dt$ on $(0,1)$. By the beta integral,
\begin{equation}\label{eq:numoments}
 \int t^n\,d\nu(t)=\frac{\Gamma(n+\frac12)\Gamma(\frac32)}{\pi\,\Gamma(n+2)}=\frac{1}{2(n+1)4^n}\binom{2n}{n},\qquad n\ge0 .
\end{equation}
The generating function of the Catalan numbers $\frac{1}{n+1}\binom{2n}n$ gives, for $0\le x<1$,
\begin{equation}\label{eq:sqrtidentity}
 \sqrt{1-x}=1-\sum_{n\ge0}\frac{x^{n+1}}{2(n+1)4^n}\binom{2n}{n}=1-\int\frac{x}{1-tx}\,d\nu(t).
\end{equation}

\begin{lemma}\label{lem:quad}
Let $m\ge1$, $N=2m+1$, $t_j=\cos^2(\pi j/N)$ and $w_j=2(1-t_j)/N$ for $1\le j\le m$.
\begin{enumerate}
\item $\sum_jw_jf(t_j)=\int f\,d\nu$ for every polynomial $f$ of degree at most $2m-1$; in particular $\sum_jw_j=\frac12$.
\item $N^{-2}\le t_j\le1-4N^{-2}$, and $\sum_jw_j/t_j\le N^2$.
\item For $0\le x<1$, $\big|\sqrt{1-x}-\big(1-\sum_jw_j\frac{x}{1-t_jx}\big)\big|\le\frac{x^{2m+1}}{2(1-x)}$. This is at most $2^{-2m-1}$ for $x\le\frac12$ and at most $(3/5)^{2m}$ for $x\le\frac9{16}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The substitution $t=(1+\cos\vartheta)/2$, $\vartheta\in[0,\pi]$, turns $\nu$ into $(1-\cos\vartheta)\,d\vartheta/(2\pi)$. For $f$ of degree at most $2m-1$, $g(\vartheta)=f(\frac{1+\cos\vartheta}2)(1-\cos\vartheta)$ is an even trigonometric polynomial of degree at most $2m<N$, so
\[
 \int f\,d\nu=\frac1{4\pi}\int_{-\pi}^{\pi}g\,d\vartheta=\frac{1}{2N}\sum_{l=0}^{N-1}g\Big(\frac{2\pi l}N\Big)=\frac1N\sum_{l=1}^mg\Big(\frac{2\pi l}N\Big)=\sum_{l=1}^mw_lf(t_l),
\]
because the average over the $N$-th roots of unity integrates every frequency below $N$ exactly, $g(0)=0$, $g(2\pi l/N)=g(2\pi(N-l)/N)$, and $1-\cos(2\pi l/N)=2(1-t_l)$.
(2) $t_j\ge t_m=\sin^2(\pi/(2N))\ge N^{-2}$ and $t_j\le t_1=1-\sin^2(\pi/N)\le1-4N^{-2}$, by $\sin x\ge2x/\pi$ on $[0,\pi/2]$. Then $w_j/t_j\le2/(Nt_j)\le2N$ and $\sum_jw_j/t_j\le2mN<N^2$.
(3) By \eqref{eq:sqrtidentity} and $x/(1-tx)=\sum_{n\ge0}x^{n+1}t^n$, the error is $\sum_{n\ge2m}x^{n+1}(\int t^nd\nu-\sum_jw_jt_j^n)$. Both terms in the bracket lie in $[0,\frac12]$, so the error is at most $\frac12\sum_{n\ge2m}x^{n+1}=x^{2m+1}/(2(1-x))$. For $x\le\frac9{16}$ this is at most $\frac9{14}(\frac9{16})^{2m}\le(\frac35)^{2m}$.
\end{proof}

\subsection{Part (a): one round with exact scores}
\begin{proof}[Proof of \cref{thm:main}(a)]
Let $m=\lceil\frac12\log_2d\rceil$ and let $t_j,w_j$ be as in \cref{lem:quad}. Draw $g\sim\N(0,I_d)$, query $F(t_j/2,g)$ for $1\le j\le m$ in one round, and output
\[
 \hat X=g-\sum_{j=1}^m\frac{w_j}{t_j}\big(F(t_j/2,g)-g\big).
\]
With the exact oracle, $\hat X=S(B)g$ where, for an eigenvalue $\lambda$ of $B$ and $x=\lambda/2\in[0,\frac12]$,
\[
 S(\lambda)=1-\sum_j\frac{w_j}{t_j}\Big(\frac{1}{1-t_jx}-1\Big)=1-\sum_jw_j\frac{x}{1-t_jx}.
\]
By \cref{lem:quad}(3), $\abs{S(\lambda)-\sqrt{1-x}}\le\epsilon_0:=2^{-2m-1}\le\frac18$. Since $\sqrt{1-x}\ge2^{-1/2}$, the ratio $\rho=S(\lambda)^2/(1-x)$ satisfies $\abs{\rho-1}\le\sqrt2\epsilon_0(2+\sqrt2\epsilon_0)\le3.08\,\epsilon_0$ and $\rho\ge\frac12$. The output law is $\N(0,S(B)^2)$, and $S(B)^2$ commutes with $C=I-B/2$. By \cref{lem:gauss}(4) and Pinsker's inequality,
\[
 \TV\le\sqrt{\tfrac12\KL}\le\tfrac12\sqrt d\cdot3.08\,\epsilon_0=0.77\sqrt d\,4^{-m}\le0.8\,d^{-1/2}.\qedhere
\]
\end{proof}

\subsection{Interpolation lemmas}
\begin{lemma}[Lagrange coefficients]\label{lem:lagrange}
Let $N\ge1$ and let $\ell_0,\dots,\ell_N$ be the Lagrange basis polynomials of the nodes $0,\frac1N,\dots,1$. Then $\sum_{i=0}^N\abs{[t^j]\ell_i}\le4^NN^N/N!\le(4e)^N$ for every $j$.
\end{lemma}
\begin{proof}
$\ell_i(t)=\prod_{l\ne i}(Nt-l)/\prod_{l\ne i}(i-l)$. The denominator has modulus $i!(N-i)!$. The numerator is a product of $N$ linear factors whose coefficients have absolute sum at most $2N$, so each of its coefficients has modulus at most $(2N)^N$. Summing $1/(i!(N-i)!)$ over $i$ gives $2^N/N!$, and $N^N/N!\le e^N$.
\end{proof}

\begin{lemma}[Interpolation bias]\label{lem:bias}
Let $0<h\le\frac1{12}$, $k\ge1$, $N=3k-1$, and $0=s_0<s_1<\dots<s_N\le h$. For $\lambda\in[0,1]$ let $P_\lambda$ be the polynomial of degree at most $N$ that interpolates $f_\lambda(s)=1/(1-s\lambda)$ at $s_0,\dots,s_N$. Then
\[
 f_\lambda(s)-P_\lambda(s)=\frac{\lambda^{N+1}\prod_{i=0}^N(s-s_i)}{(1-s\lambda)\prod_{i=0}^N(1-s_i\lambda)},
\]
and $\abs{\lambda^j-[s^j]P_\lambda}\le(2/(1-h))^{3k}h^{3k-j}$ for $0\le j<2k$.
\end{lemma}
\begin{proof}
For $\lambda=0$ both sides vanish. For $\lambda>0$, $q(s)=1-(1-s\lambda)P_\lambda(s)$ has degree at most $N+1$ and vanishes at the $N+1$ nodes, so $q=c\prod_i(s-s_i)$, and $q(1/\lambda)=1$ gives $c=\lambda^{N+1}/\prod_i(1-s_i\lambda)$. Dividing by $1-s\lambda$ gives the formula. Expand around $s=0$ using $1/(1-s\lambda)=\sum_n(s\lambda)^n$. Since $s_0=0$, the coefficient of $s^l$ in $\prod_i(s-s_i)$ is $0$ for $l=0$ and $\pm e_{N+1-l}(s_1,\dots,s_N)$ for $l\ge1$, where $e_r$ is the elementary symmetric polynomial, and $\abs{e_{N+1-l}}\le\binom N{N+1-l}h^{N+1-l}\le\binom{N}{N+1-l}h^{N+1-j}$ for $l\le j$. Since $[s^j]f_\lambda=\lambda^j$,
\[
 \abs{\lambda^j-[s^j]P_\lambda}\le\frac{1}{(1-h)^{N+1}}\sum_{l=1}^j\binom N{N+1-l}h^{N+1-j}\le\Big(\frac{2}{1-h}\Big)^{3k}h^{3k-j}.\qedhere
\]
\end{proof}

\subsection{The sampler for approximate scores}
Let $A\ge11$ and $d\ge134$. The sampler keeps two independent seeds $g_1,g_2\sim\N(0,I_d)$ and, at stage $k\in\{1,2,4,\dots\}$, vectors $u_{a,j}$ for $a\in\{1,2\}$ and $0\le j<k$, meant to approximate $B^jg_a$. Initially $k=1$ and $u_{a,0}=g_a$. Stage $k$ is \emph{terminal} if $k\ge\frac34\log d$.

\emph{A nonterminal stage $k$} is one round. Put
\[
 h=\tfrac1{12}d^{-13/(25k)},\qquad N=3k-1,
\]
draw $\rho$ uniform on $[\frac9{10},1]$, independent of everything, and put $s_i=\rho hi/N$ for $0\le i\le N$. For $s\in(0,h]$ and $b\in\{1,2\}$ let
\[
 c_{b,s}=\frac1{\sqrt2}\sum_{j<k}\binom{1/2}{j}(-2s)^ju_{b,j}.
\]
For $a\in\{1,2\}$, $b=3-a$ and $1\le i\le N$, draw $\xi_{a,i}\sim\N(0,I_d)$ independent of everything else, form the probe pair
\[
 y^\pm_{a,i}=c_{b,s_i}+\tfrac12\xi_{a,i}\pm\tfrac12g_a,
\]
and query $F(s_i,y^+_{a,i})$ and $F(s_i,y^-_{a,i})$. All $4N$ queries of the stage form one round. Put $v_{a,0}=g_a$ and $v_{a,i}=F(s_i,y^+_{a,i})-F(s_i,y^-_{a,i})$ for $i\ge1$. Let $P_a$ be the vector polynomial of degree at most $N$ with $P_a(s_i)=v_{a,i}$ for $0\le i\le N$, and set $u_{a,0}=g_a$ and $u_{a,j}=[s^j]P_a$ for $1\le j<2k$. Then replace $k$ by $2k$.

\emph{At the terminal stage} draw $\xi\sim\N(0,I_d)$ and output
\[
 \hat X=\sqrt{\tfrac{63}{64}}\sum_{j<k}\binom{1/2}{j}\Big(-\frac{32}{63}\Big)^ju_{1,j}+\tfrac18\xi .
\]

With the exact oracle, $v_{a,i}=R_{s_i}(y^+_{a,i}-y^-_{a,i})=R_{s_i}g_a$ for every centre. The ideal centre is $c^*_{b,s}=(\frac12I-sB)^{1/2}g_b=\frac1{\sqrt2}\sum_{j\ge0}\binom{1/2}{j}(-2sB)^jg_b$; the series converges because $\norm{2sB}\le\frac16$. The ideal probes $y^{*\pm}_{a,i}=c^*_{b,s_i}+\frac12\xi_{a,i}\pm\frac12g_a$ are linear in the independent Gaussian vectors $g_b,\xi_{a,i},g_a$, so, given $\rho$, each has the law $\N(0,(\frac12I-s_iB)+\frac14I+\frac14I)=P_{s_i}$, the training law at its level.

\emph{Rounds and queries.} The nonterminal stages are $k=2^r$ with $2^r<\frac34\log d$, that is $0\le r<R:=\lceil\log_2(\frac34\log d)\rceil$. They use $\sum_{r<R}4(3\cdot2^r-1)<12\cdot2^R<18\log d$ queries, since $2^{R-1}<\frac34\log d$.

\subsection{Analysis}
Let $\theta=d^{-21/2}$. Call stage $k$ \emph{successful} if $\norm{e_{s_i}(y^\pm_{a,i})}\le\theta$ for all its probes, where $e_s(y)=F(s,y)-R_sy$. Let $\mathcal E_0=\{\norm{g_1},\norm{g_2}\le2\sqrt d\}$; by \cref{lem:gauss}(3), $\Prob(\mathcal E_0^c)\le2e^{-0.8d}$.

\begin{lemma}[Induction step]\label{lem:induction}
Suppose $\mathcal E_0$ holds, stage $k$ is nonterminal and $\norm{u_{a,j}-B^jg_a}\le d^{-1/50}$ for $a\in\{1,2\}$ and $j<k$. Then $\norm{c_{b,s}-c^*_{b,s}}\le0.22\,d^{-1/50}$ for $s\in(0,h]$. If moreover stage $k$ is successful, the new vectors satisfy $\norm{u_{a,j}-B^jg_a}\le d^{-1/50}$ for $j<2k$.
\end{lemma}
\begin{proof}
\emph{Centres.} We have $\abs{\binom{1/2}j}\le\frac12$ for $j\ge1$, $u_{b,0}=g_b$ and $2s\le2h\le\frac16$. Hence
\[
 \sqrt2\,\norm{c_{b,s}-c^*_{b,s}}\le\sum_{j\ge1}\tfrac12\big(\tfrac16\big)^jd^{-1/50}+\sum_{j\ge k}\tfrac12(2h)^j\norm{g_b}\le\tfrac1{10}d^{-1/50}+\tfrac65(2h)^k\sqrt d .
\]
Since $(2h)^k=6^{-k}d^{-13/25}$ and $\frac12-\frac{13}{25}=-\frac1{50}$, the last term is at most $\frac65\cdot\frac16d^{-1/50}$. Thus $\norm{c-c^*}\le\frac{0.3}{\sqrt2}d^{-1/50}\le0.22\,d^{-1/50}$.

\emph{New vectors.} By linearity, $u_{a,j}-B^jg_a=\sum_{i=1}^N(v_{a,i}-R_{s_i}g_a)[s^j]\ell_i+\big([s^j]\textstyle\sum_iR_{s_i}g_a\ell_i-B^jg_a\big)$, where $\ell_i$ are the Lagrange basis polynomials of $s_0,\dots,s_N$; the term $i=0$ vanishes because $v_{a,0}=g_a=R_0g_a$. On success $\norm{v_{a,i}-R_{s_i}g_a}\le2\theta$. With $H=\rho h\ge\frac9{10}h$, $[s^j]\ell_i=H^{-j}[t^j]\tilde\ell_i$ for the Lagrange basis $\tilde\ell_i$ of $0,\frac1N,\dots,1$. By \cref{lem:lagrange}, for $j<2k$ the first sum has norm at most
\[
 2\theta(4e)^{3k}\Big(\frac{10}{9h}\Big)^{2k}=2\theta\,d^{26/25}e^{k(3\log(4e)+2\log(40/3))}\le2\theta\,d^{26/25+\frac34\cdot12.34}\le2\theta d^{10.3}=2d^{-0.2},
\]
using $k<\frac34\log d$. The second term equals $\varphi_j(B)g_a$ with $\varphi_j(\lambda)=[s^j]P_\lambda-\lambda^j$, by the spectral theorem. By \cref{lem:bias} and $h^{3k-j}\le h^{k+1}$,
\[
 \abs{\varphi_j(\lambda)}\le h\Big(\big(\tfrac{2}{1-h}\big)^3h\Big)^k\le h\Big(\frac{(24/11)^3}{12}\Big)^kd^{-13/25}=h\Big(\frac{1152}{1331}\Big)^kd^{-13/25},
\]
so $\norm{\varphi_j(B)g_a}\le2h\,d^{-1/50}\le\frac16d^{-1/50}$. Finally $2d^{-0.2}\le\frac56d^{-1/50}$ for $d\ge134$.
\end{proof}

\begin{lemma}[Bad replies]\label{lem:badreplies}
Let $F\in\Fint(B)$ and let $\mathcal S_k$ be the event that $\mathcal E_0$ holds and all stages before $k$ are successful. For each nonterminal stage $k$, each $a$ and each $i\ge1$,
\[
 \Prob\big(\mathcal S_k\text{ and }\max_\pm\norm{e_{s_i}(y^\pm_{a,i})}>\theta\big)\le360\,k\,d^{21+13/25-2A}+0.176\,d^{-1/50}.
\]
\end{lemma}
\begin{proof}
Let $\mathcal F$ be the $\sigma$-field generated by everything drawn or returned before stage $k$, together with $\rho$. The centre $c=c_{b,s_i}$, the ideal centre $c^*=c^*_{b,s_i}$, $g_a$ and $s_i$ are $\mathcal F$-measurable, and $\xi=\xi_{a,i}$ is independent of $\mathcal F$. The pair $(y^+_{a,i},y^-_{a,i})$ is the image of $c+\frac12\xi$ under the $\mathcal F$-measurable map $w\mapsto(w+\frac12g_a,w-\frac12g_a)$, and the ideal pair is the image of $c^*+\frac12\xi$ under the same map. By \cref{lem:gauss}(1), conditionally on $\mathcal F$, the probability that the actual pair is bad exceeds that of the ideal pair by at most $\norm{c-c^*}\cdot2/\sqrt{2\pi}\le0.8\cdot0.22\,d^{-1/50}$ on $\mathcal S_k$, by \cref{lem:induction}. Since $\mathcal S_k\in\mathcal F$, taking expectations shows that the probability in question is at most $\Prob(\text{ideal pair bad})+0.176\,d^{-1/50}$. Thus the replacement is made conditionally on $\rho$ and the past, and the probability for the ideal pair is then averaged over $\rho$.

The ideal pair depends only on $(g_a,g_b,\xi_{a,i},\rho)$, which have their original independent laws. Given $\rho$, each ideal probe has law $P_{s_i}$. The level $s_i$ is uniform on $[\frac{9hi}{10N},\frac{hi}{N}]$, so it has a density at most $10N/(hi)\le10N/h$, supported in $[0,h]\subset[0,\frac1{12}]$. By Markov's inequality, averaging over $\rho$, each of the two probes is bad with probability at most
\begin{equation}\label{eq:markov}
 \theta^{-2}\,\frac{10N}{h}\int_0^{1/12}\E\norm{e_s(Y_s)}^2ds\le d^{21}\frac{5N}{h}\mathcal R(F)\le\frac{5N}{h}d^{21-2A}.
\end{equation}
Finally $N/h=12(3k-1)d^{13/(25k)}\le36k\,d^{13/25}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(b$'$)]
On $\mathcal E_0$ the hypothesis of \cref{lem:induction} holds at $k=1$. If $\mathcal E_0$ holds and some stage fails, there is a first failing stage $k$, and $\mathcal S_k$ holds there. Stage $k$ has $2N\le6k$ pairs. Summing \cref{lem:badreplies} over the nonterminal stages $k=2^r<\frac34\log d$, and using $\sum_kk\le\frac32\log d$ and $\sum_kk^2\le\frac43(\frac34\log d)^2$,
\begin{align*}
 \Prob(\mathcal E_0\text{ and some stage fails})&\le6\cdot360\cdot\tfrac34(\log d)^2d^{21.52-2A}+6\cdot0.176\cdot\tfrac32\,d^{-1/50}\log d\\
 &\le1620(\log d)^2d^{21.52-2A}+1.6\,d^{-1/50}\log d .
\end{align*}
Let $\mathcal E$ be the event that $\mathcal E_0$ holds and all stages succeed. On $\mathcal E$, \cref{lem:induction} and induction give $\norm{u_{1,j}-B^jg_1}\le d^{-1/50}$ for $j<k$ at the terminal stage, where $k\ge\frac34\log d$. Let $c$ be the terminal centre (the output without $\frac18\xi$) and $c^*=(C-\frac1{64}I)^{1/2}g_1=\sqrt{63/64}\sum_{j\ge0}\binom{1/2}j(-\frac{32}{63}B)^jg_1$, which is valid because $C-\frac1{64}I=\frac{63}{64}(I-\frac{32}{63}B)$. Then $c^*+\frac18\xi\sim\N(0,C)$ exactly. Using $\abs{\binom{1/2}{j}}\le\frac12j^{-3/2}$ for $j\ge1$ (by induction, since the ratio of consecutive terms is $(j-\frac12)/(j+1)\le(j/(j+1))^{3/2}$),
\[
 \norm{c-c^*}\le\tfrac12\sum_{j\ge1}\big(\tfrac{32}{63}\big)^jd^{-1/50}+\tfrac12k^{-3/2}\big(\tfrac{32}{63}\big)^k\tfrac{63}{31}\cdot2\sqrt d\le0.52\,d^{-1/50}+2.033\,k^{-3/2}d^{-0.008},
\]
because $\sqrt d(\frac{32}{63})^k\le d^{1/2-\frac34\log(63/32)}\le d^{-0.008}$. We condition on everything except $\xi$ and apply \cref{lem:gauss}(1) with $\sigma=\frac18$. On $\mathcal E$, the total variation between the laws of $c+\frac18\xi$ and $c^*+\frac18\xi$ is at most $\frac{8}{\sqrt{2\pi}}\norm{c-c^*}\le3.1916\norm{c-c^*}$. Hence
\[
 \TV(\mathcal L(\hat X),\N(0,C))\le\Prob(\mathcal E^c)+1.66\,d^{-1/50}+6.49\,k^{-3/2}d^{-0.008}.
\]
Since $k\ge\frac34\log d$, we have $6.49k^{-3/2}\le6.49(\frac43)^{3/2}(\log d)^{-3/2}\le10(\log d)^{-3/2}$. Also $1.66d^{-1/50}+1.6d^{-1/50}\log d\le2.5d^{-1/50}\log d$ for $\log d\ge2$. Adding $\Prob(\mathcal E_0^c)\le2e^{-0.8d}$ gives $\varepsilon_d$.
\end{proof}

\section{Noise and velocity prediction}\label{sec:transfer}

\begin{lemma}\label{lem:velocity}
For $t\in(0,1)$ let $s=s(t)$, $r=r(t)$ and $\theta=\theta(t)$ be as in \eqref{eq:st}. Then $\theta'(t)=r^{-2}$, $r'(t)=\sin\theta-\cos\theta$, $s'(t)=t(1-t)/r^4\le1$, and for every $y\in\R^d$
\begin{equation}\label{eq:recovery}
 U_t(ry)=r'y-\frac{\cot\theta}{r}(R_s-I)y,\qquad R_sy=y-r\tan\theta\,\big(U_t(ry)-r'y\big).
\end{equation}
Moreover $r\tan\theta\le5^{-1/2}$ when $s\le\frac1{12}$, and $r^{-1}\cot\theta\cdot2s=\sin\theta\cos\theta/r\le2^{-1/2}$.
\end{lemma}
\begin{proof}
$\theta=\arctan(t/(1-t))$ gives $\theta'=1/((1-t)^2+t^2)=r^{-2}$, and $r'=(2t-1)/r=\sin\theta-\cos\theta$. From \eqref{eq:st}, $s'(t)=\sin\theta\cos\theta\,\theta'=t(1-t)/r^4$; with $p=t(1-t)\in[0,\frac14]$ this is $p/(1-2p)^2\le1$. Everything is diagonal in an eigenbasis of $B$; fix an eigenvalue $\lambda$ and put $c=1-\lambda/2$. Then $Z_t=rY_s$ with $Y_s=\cos\theta\,G+\sin\theta\,X$, $\operatorname{Var}Y_s=1-s\lambda$ and $\operatorname{Cov}(X-G,Y_s)=c\sin\theta-\cos\theta$, so $U_t(ry)=(c\sin\theta-\cos\theta)y/(1-s\lambda)$. A direct computation, using $\sin\theta+\cos\theta=1/r$ and $2s=\sin^2\theta$, gives
\[
 U_t(ry)-r'y=-\frac{\lambda}2\,\frac{\sin\theta\cos\theta(\sin\theta+\cos\theta)}{1-s\lambda}\,y=-\frac{\cot\theta}{r}\,\frac{s\lambda}{1-s\lambda}\,y ,
\]
which is the first identity since $R_s-I$ acts as $s\lambda/(1-s\lambda)$. The second follows by solving for $R_sy$. If $s\le\frac1{12}$ then $\sin^2\theta\le\frac16$, $\tan\theta\le5^{-1/2}$ and $r\le1$. Finally $\sin\theta\cos\theta\le\frac12$ and $r\ge2^{-1/2}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(c)]
\emph{Lower bounds.} For the hard oracle $F_O$ of \cref{sec:lower} define $N_O(s,y)=\sqrt{1-2s}\,F_O(s,y)$, and for $t\in(0,1)$, with $y=z/r$,
\[
 V_O(t,z)=r'y-\frac{\cot\theta}{r}\big(F_O(s,y)-y\big),
\]
with $V_O(0,z)=-z=U_0(z)$ and $V_O(1,z)=z=U_1(z)$. By \cref{lem:velocity}, $V_O(t,z)-U_t(z)=-r^{-1}\cot\theta\,(F_O(s,y)-R_sy)$, and $N_O(s,y)-\sqrt{1-2s}R_sy=\sqrt{1-2s}(F_O(s,y)-R_sy)$. By \cref{lem:accuracy}, which bounds the score error by $4s^2\alpha_d$, both have mean-square error at most $\alpha_d\le d^{-2A}$ at every level; for the velocity we use $Z_t=rY_s$ and $(r^{-1}\cot\theta)^2\,4s^2\le\frac12$. A sampler $S$ for noise or velocity oracles can be simulated by a score sampler $S'$ with the same rounds and at most the same queries: $S'$ answers a noise query $(s,y)$ with $s<\frac12$ by querying $F$ at $(s,y)$ and multiplying by $\sqrt{1-2s}$, and answers $s=\frac12$ by $0$; it answers a velocity query $(t,z)$ with $t\in(0,1)$ by querying $F$ at $(s(t),z/r(t))$ and applying the formula above, and answers $t\in\{0,1\}$ by $\mp z$. With the oracle $F_O$, $S'$ produces the same output law as $S$ with $N_O$ or $V_O$. The proof of part (b), applied to $S'$, gives an $O$ for which $S'$ with $F_O$, and hence $S$ with $N_O$ or $V_O$, has total variation at least $1-\delta_d$.

\emph{Upper bounds.} The sampler of \cref{sec:upper} queries only levels $s\le h\le\frac1{12}$, and its analysis uses the oracle only through the bound $\int_0^{1/12}\E\norm{e_s(Y_s)}^2ds\le\frac12\mathcal R(F)$ in \eqref{eq:markov}. Given a noise oracle $N$, use $F(s,y)=N(s,y)/\sqrt{1-2s}$ for $s\le\frac1{12}$. Then $\E\norm{F(s,Y_s)-R_sY_s}^2\le\frac65\E\norm{N(s,Y_s)-\sqrt{1-2s}R_sY_s}^2$, so the integral is at most $\frac65$ times half the noise loss, and the constant $1620$ becomes $1944$. Given a velocity oracle $V$, answer a score query $(s,y)$ with $s\le\frac1{12}$ by one query of $V$ at $(t,r(t)y)$, where $s(t)=s$, using the second identity of \eqref{eq:recovery}. The input $r(t)Y_s$ has the law of $Z_t$, so $\E\norm{F(s,Y_s)-R_sY_s}^2\le\frac15\E\norm{V(t,Z_t)-U_t(Z_t)}^2$, and with $ds=s'(t)\,dt\le dt$,
\[
 \int_0^{1/12}\E\norm{F(s,Y_s)-R_sY_s}^2ds\le\frac15\int_0^1\E\norm{V(t,Z_t)-U_t(Z_t)}^2dt\le\frac25\cdot\frac12 d^{-2A}.
\]
So the bound of part (b$'$) holds with an even smaller constant.
\end{proof}

\section{Smooth oracles}\label{sec:smooth}

Throughout this section $\norm{T}$ denotes the norm of a multilinear map as defined in \cref{sec:model}. For a $C^2$ field $e$ on $\R^d$, $\Delta e=\sum_{i=1}^dD^2e(\mathbf e_i,\mathbf e_i)$ is the componentwise Laplacian, where $\mathbf e_i$ are the coordinate vectors, so $\norm{\Delta e}\le d\,\norm{D^2e}$.

\subsection{A smooth hard family}\label{sec:smooth-construction}
Fix $A>0$ and $0<\beta<1$, and let $L=\lceil\log d\rceil$, $\gamma=(1-\beta)/8$, $e_d=d^{-\gamma}$ and $\delta=d^{-4(A+5)}$. Let $\Lambda$ be diagonal with eigenvalue $\lambda_i=\frac14+\frac{i}{2L}$ on a block $I_i$ of $n_i\in\{\lfloor d/(L+1)\rfloor,\lceil d/(L+1)\rceil\}$ coordinates, $0\le i\le L$, and put $n=\lfloor d/(L+1)\rfloor$ and $\mu=\sum_i(n_i/d)\,\delta_{\lambda_i}$. For $O\in O(d)$ let $B=O\Lambda O^\top$, so $\frac14I\preceq B\preceq\frac34I$. For $s\in[0,\frac12]$, $y\in\R^d$ and $r\ge0$ put
\[
 M_r(s,y)=\frac{y^\top B^ry}{d}-\int x^r(1-sx)\,d\mu(x),\qquad q_j(y)=y^\top B^jy .
\]
Note that $\int x^r(1-sx)\,d\mu=\E[Y_s^\top B^rY_s]/d$. Fix $C^\infty$ functions $a,b:\R\to[0,1]$ with $a=0$ on $(-\infty,1]$, $a=1$ on $[2,\infty)$, $b=1$ on $[-\frac12,\frac12]$ and $b=0$ outside $(-1,1)$. Fix an integer $J\ge32$. Put $\Phi_j=1$ for $j\le J$, and for $j>J$
\[
 w_j(s)=e_d+s^{\lfloor j/8\rfloor},\qquad \Phi_j(s,y)=a\big(s^j/\delta\big)\prod_{r=0}^jb\big(M_r(s,y)/w_j(s)\big),
\]
with $s^0=1$ and $a(0)=0$. Define
\[
 U_s(y)=\frac12\sum_{j\ge0}s^j\,\Phi_j(s,y)\,q_j(y),\qquad F(s,y)=\nabla_yU_s(y).
\]
For $j>J$ the factor $a(s^j/\delta)$ vanishes unless $s^j>\delta$, so for each $s$ the sum is finite. Hence $U_s\in C^\infty(\R^d)$, $U_s$ is even, $F$ is jointly Borel, $F(0,y)=y=R_0y$, and
\begin{equation}\label{eq:smoothF}
 F(s,y)=\sum_{j\ge0}s^j\Big[\Phi_jB^jy+\frac{q_j(y)}{d}\sum_{r=0}^j\frac{\partial\Phi_j}{\partial M_r}\,B^ry\Big].
\end{equation}
In the frame of $O$, $O^\top F(s,Ou)=\phi(s,u)$ with $\phi$ given by \eqref{eq:smoothF} with $\Lambda$ in place of $B$ and $u$ in place of $y$; the scalars $\Phi_j$, $\partial\Phi_j/\partial M_r$ and $q_j$ depend only on $s$, on the numbers $u^\top\Lambda^ru$ and on public parameters. So $F$ has the form \eqref{eq:equivariant}.

Call an index $j$ \emph{active} at $(s,y)$ if $j\le J$, or if $j>J$, $s^j>\delta$ and $\abs{M_r(s,y)}<w_j(s)$ for all $0\le r\le j$. If $j>J$ is not active, then $\Phi_j$ and all $\partial\Phi_j/\partial M_r$ vanish at $(s,y)$, because $a$ vanishes on $(-\infty,1]$ and $b,b'$ vanish outside $(-1,1)$. By \eqref{eq:smoothF}, the reply at $(s,y)$ is a combination, with scalar coefficients, of the vectors $B^ry$ with $r$ at most the largest active index. At $s=0$ only the indices $j\le J$ are active.

\begin{lemma}\label{lem:smoothfamily}
There is a constant $C_b\ge1$ depending only on $b$ with the following property. Let $0<\eta\le\frac18$ and $J\ge\max\{32,4\log(C_b/\eta)\}$, and suppose $e_d\le\frac12$. Then for every $O$, every $s\in[0,\frac12]$ and every $y$, the residual $e_s=F(s,\cdot)-R_s$ satisfies $\norm{D_ye_s(y)}\le\eta$ and $\norm{D^2_ye_s(y)}\le\eta d^{-1/2}$. Moreover
\[
 \E\norm{e_s(Y_s)}^2\le16\,\delta^2d+(d+1)\sqrt{2(L+1)}\,e^{-ne_d^2/256}\qquad(0\le s\le\tfrac12),
\]
which is at most $d^{-2A}$ for $d\ge d_0(A,\beta)$. In particular $F\in\cS_{A,\eta}(B)$ for such $d$.
\end{lemma}

\begin{proof}
\emph{Derivatives.} Since $R_sy=\nabla_y\frac12\sum_js^jq_j(y)$,
\[
 e_s=\sum_{j>J}\nabla_y\tau_j,\qquad \tau_j(y)=\tfrac12s^j(\Phi_j(s,y)-1)q_j(y).
\]
Write $y=\sqrt d\,z$, so $\tau_j(y)=d\,\psi_j(z)$ with $\psi_j(z)=\frac12s^j(\Phi_j-1)z^\top B^jz$, and $D_y^l\tau_j=d^{1-l/2}D^l_z\psi_j$. Thus $D_ye_s=\sum_{j>J}D_z^2\psi_j$ and $D_y^2e_s=d^{-1/2}\sum_{j>J}D^3_z\psi_j$. Write $\psi_j=\varphi_j-\frac12s^jz^\top B^jz$ with $\varphi_j=\frac12s^ja(s^j/\delta)\,\Pi_j(z)\,Q_j(z)$, $\Pi_j=\prod_{r\le j}f_r$, $f_r=b(M_r/w_j)$ and $Q_j=z^\top B^jz$. The second part has second derivative of norm at most $s^j\le2^{-j}$ and third derivative zero.

Fix $j>J$ and $s\in(0,\frac12]$; for $s=0$, $\varphi_j=0$. Since $\lfloor j/8\rfloor\ge4$, $w_j\le e_d+\frac1{16}<1$. The functions $\Pi_j$, $\varphi_j$ and all their derivatives vanish outside the support of $f_0$, which lies in $\{\abs{M_0}\le w_j\}$. There $\norm z^2\le\int(1-sx)\,d\mu+w_j\le2$. In terms of $z$, $M_r=z^\top B^rz-c_r$ with a constant $c_r$, so $\norm{D_zM_r}\le2\norm z\le2\sqrt2$, $\norm{D^2_zM_r}\le2$ and $D^3_zM_r=0$. By the chain rule, on $\{\norm z^2\le2\}$ and for $l\le3$,
\[
 \norm{D^lf_r}\le C_1w_j^{-l},\qquad C_1=\max\{1,\,2\sqrt2\norm{b'}_\infty,\,8\norm{b''}_\infty+2\norm{b'}_\infty,\,16\sqrt2\norm{b'''}_\infty+12\sqrt2\norm{b''}_\infty\},
\]
using $w_j\le1$. By the Leibniz rule, $D^l\Pi_j$ is a sum of $(j+1)^l$ terms, each a symmetrised product of derivatives of total order $l$ of the factors, so $\norm{D^l\Pi_j}\le(j+1)^lC_1^lw_j^{-l}$. Also $\abs{Q_j}\le2$, $\norm{DQ_j}\le2\sqrt2$, $\norm{D^2Q_j}\le2$ and $D^3Q_j=0$ there. Hence, for $l\le3$,
\[
 \norm{D^l\varphi_j}\le\tfrac12s^j\sum_{l'\le l}\binom l{l'}\norm{D^{l'}\Pi_j}\,\norm{D^{l-l'}Q_j}\le16C_1^3(j+1)^3s^jw_j^{-3}\le C_2(j+1)^3s^{5j/8},
\]
with $C_2=16C_1^3$, because $w_j\ge s^{\lfloor j/8\rfloor}\ge s^{j/8}$. Let $q=2^{-5/8}e^{1/4}=0.8325\ldots<1$. Then
\[
 \sum_{j>J}(j+1)^32^{-5j/8}\le e^{-J/4}\sum_{j\ge0}(j+1)^3q^j=e^{-J/4}\,\frac{1+4q+q^2}{(1-q)^4}\le6400\,e^{-J/4},
\]
since the last fraction equals $6395.27\ldots$.
This is where $\frac58\log2>\frac14$ is used. Therefore $\norm{D_ye_s}\le2^{-J}+6400C_2e^{-J/4}$ and $\norm{D^2_ye_s}\le6400C_2\,e^{-J/4}d^{-1/2}$. With $C_b=1+6400C_2$ and $J\ge4\log(C_b/\eta)$ both are at most $\eta$ and $\eta d^{-1/2}$.

\emph{Accuracy.} Let $\mathcal T_s$ be the set of $y$ with $\abs{\norm{\Pi_iy}^2/n_i-(1-s\lambda_i)}\le e_d/4$ for all $i$, where $\Pi_i=O\Pi_i^\Lambda O^\top$. On $\mathcal T_s$, $M_r=\sum_i(n_i/d)\lambda_i^r(\norm{\Pi_iy}^2/n_i-(1-s\lambda_i))$ has modulus at most $e_d/4<w_j/2$ for all $r$ and $j$, so $b(M_r/w_j)=1$ and $b'(M_r/w_j)=0$. By \eqref{eq:smoothF}, $F(s,y)=\sum_{j\le J}s^jB^jy+\sum_{j>J}s^ja(s^j/\delta)B^jy$ there. Since $a(x)=1$ for $x\ge2$,
\[
 \norm{e_s(y)}\le\sum_{j:\,s^j<2\delta}s^j\norm y\le\frac{2\delta}{1-s}\norm y\le4\delta\norm y\qquad(y\in\mathcal T_s).
\]
For every $y$, $e_s$ is odd, so $e_s(0)=0$ and $\norm{e_s(y)}\le\eta\norm y\le\frac18\norm y$. By \cref{lem:chi2}, $\Prob(Y_s\notin\mathcal T_s)\le2(L+1)e^{-ne_d^2/128}$. With \cref{lem:gauss}(2) and the Cauchy--Schwarz inequality,
\[
 \E\norm{e_s(Y_s)}^2\le16\delta^2d+\tfrac1{64}(d+1)\sqrt{2(L+1)}\,e^{-ne_d^2/256}.
\]
The final claim follows because $\delta^2d=d^{1-8(A+5)}$ and $ne_d^2$ grows like $d^{1-2\gamma}/\log d$.
\end{proof}

\subsection{A moment lemma}
\begin{lemma}\label{lem:moment}
Let $L\ge8$, $d\ge2(L+1)$ and $\mu$ be as in \cref{sec:smooth-construction}, and let $C_M=2(96e)^2$. Let $p$ be a real polynomial with $p\ge0$ on $\R$, $0<s\le\frac12$, and suppose that $D(x)=p(x)-(1-sx)$ has degree at most $k$, where $1\le k\le L/8$. Then
\[
 1\le\Big(\frac{C_M}{s}\Big)^k\max_{0\le r\le k}\Big|\int x^rD(x)\,d\mu(x)\Big| .
\]
\end{lemma}
\begin{proof}
Let $a$ be the sum of the absolute values of the coefficients of $D$, $u=(\int D^2d\mu)^{1/2}$ and $W=\max_{r\le k}\abs{\int x^rD\,d\mu}$. Each node carries mass $n_i/d\ge\frac1{L+1}-\frac1d\ge\frac1{2(L+1)}$. By Chebyshev's inequality the nodes with $\abs{D(\lambda_i)}>3u$ have total mass at most $\frac19$, so there are at most $\frac29(L+1)$ of them, and at least $g\ge\frac79(L+1)$ nodes with $\abs{D(\lambda_i)}\le3u$. List these good nodes in increasing order and select those of ranks $1+\lfloor j(g-1)/k\rfloor$, $0\le j\le k$. Consecutive selected ranks differ by at least $\lfloor(g-1)/k\rfloor\ge(g-1)/k-1$, and $(g-1)-k\ge\frac79(L+1)-1-\frac L8\ge\frac L4$. Since consecutive nodes are $\frac1{2L}$ apart, the selected nodes $x_0<\dots<x_k$ satisfy $\abs{x_j-x_h}\ge\abs{j-h}/(8k)$.

By Lagrange interpolation at these nodes, $D=\sum_jD(x_j)\ell_j$. The numerator $\prod_{h\ne j}(x-x_h)$ has coefficients of absolute sum at most $2^k$ because $0\le x_h\le1$, and the denominator has modulus at least $j!(k-j)!/(8k)^k$. Hence
\[
 a\le3u\,2^k(8k)^k\sum_{j=0}^k\frac{1}{j!(k-j)!}=3u\frac{(32k)^k}{k!}\le3(32e)^ku .
\]
Writing $D=\sum_rd_rx^r$ in $u^2=\int D\cdot D\,d\mu$ gives $u^2\le aW$, so $a^2\le9(32e)^{2k}aW$ and $a\le9(32e)^{2k}W$. Finally $D(2/s)=p(2/s)+1\ge1$ and $\abs{D(2/s)}\le a(2/s)^k$. Therefore $1\le9(32e)^{2k}(2/s)^kW\le(18(32e)^2/s)^kW$, and $18(32e)^2=C_M$.
\end{proof}

\subsection{Proof of the lower bound in \texorpdfstring{\cref{thm:smooth}}{Theorem 3.5}}\label{sec:smooth-lower}
\begin{lemma}[One round is necessary]\label{lem:oneround}
Let $q\ge2$ be an integer and $d\ge q$. Every sampler with no rounds has worst-case total variation at least $1-\frac1q-2q\,e^{-\lfloor d/q\rfloor/512}$, even when restricted to the exact oracle and to diagonal $B$ with entries in $\{\frac14,\frac34\}$.
\end{lemma}
\begin{proof}
Fix disjoint coordinate blocks $\beta_1,\dots,\beta_q$ of size $\lfloor d/q\rfloor$. For $1\le c\le q$ let $B_c$ be diagonal with entry $\frac34$ on $\beta_c$ and $\frac14$ elsewhere. Under $\N(0,C_{B_c})$ the coordinates have variance $\frac58$ on $\beta_c$ and $\frac78$ elsewhere. Let $\mathcal E_c$ be the event that the mean square of the coordinates in $\beta_c$ is at most $\frac58\cdot\frac98$ and the mean square in every other block is at least $\frac78\cdot\frac78$. Since $\frac{45}{64}<\frac{49}{64}$, the events $\mathcal E_1,\dots,\mathcal E_q$ are disjoint. By \cref{lem:chi2} with $x=\frac18$, $\N(0,C_{B_c})(\mathcal E_c)\ge1-2qe^{-\lfloor d/q\rfloor/512}$. A sampler with no rounds has one output law $\nu$ for all $c$, and $\sum_c\nu(\mathcal E_c)\le1$, so $\nu(\mathcal E_c)\le\frac1q$ for some $c$.
\end{proof}

\begin{proof}[Proof of the lower bound in \cref{thm:smooth}]
Let $A>0$ and put
\[
 u=\log(1/\eta),\qquad J=\max\{32,\lceil4\log(C_b/\eta)\rceil\},\qquad P=\lfloor d^\beta\rfloor+1,
\]
\[
 K_0=\frac{8(A+5)}{\gamma},\qquad K'=2K_0+2,
\]
\[
 k'_{\max}=\min\Big\{\frac L8,\ \frac{\gamma\log d/2-\log10}{\log C_M}\Big\},\qquad T'_*=\Big\lfloor\frac{\log(k'_{\max}/(2(J+1)))}{\log K'}\Big\rfloor .
\]
Let $d$ be so large that $e_d\le\frac12$, $L\ge8$, $d\ge2(L+1)$, $2P\le d$ and \cref{lem:smoothfamily} gives $\E\norm{e_s(Y_s)}^2\le d^{-2A}$. Consider a sampler with budget $\lfloor d^\beta\rfloor$ and $T\le T'_*$ rounds, so that $2K'^T(J+1)\le k'_{\max}$, and run it with the oracle of \cref{sec:smooth-construction} for Haar-distributed $O$. Apply \cref{lem:exposure} and let $\mathcal G$ be the event of \cref{lem:gram} with $\epsilon=e_d$. Define $m_0=0$ and let $m_t$ be $m_{t-1}$ plus the largest active index over the queries of round $t$. As in \cref{lem:degree}, the preimages of the queries of round $t$ have degree at most $m_{t-1}$, and $O^\top\hat X$ has degree at most $m_T$.

\emph{Claim.} On $\mathcal G$, if $u_0=O^\top y$ has degree at most $m$ and $k=\max\{1,2m\}\le k'_{\max}$, then every index $j$ active at $(s,y)$ satisfies $j\le\max\{J,K_0k\}$.

Let $j>\max\{J,k\}$ be active. Then $s>0$, $s^j>\delta$ and $\abs{M_r(s,y)}<w_j$ for $r\le j$, in particular for $r\le k$. Let $p=H_{u_0}$ (\cref{def:degree}) and $D(x)=p(x)-(1-sx)$, of degree at most $k$. By \cref{lem:gate} applied to $u_0$, and since $\norm{\Pi_iy}=\norm{\Pi_i^\Lambda u_0}$, we have $\abs{\norm{\Pi_iy}^2/n_i-p(\lambda_i)}\le e_dp(\lambda_i)$ for all $i$. Hence, since $\lambda_i\le1$,
\[
 \Big|\int x^rD\,d\mu-M_r\Big|=\Big|\sum_i\frac{n_i}d\lambda_i^r\Big(p(\lambda_i)-\frac{\norm{\Pi_iy}^2}{n_i}\Big)\Big|\le e_d\int p\,d\mu .
\]
From $r=0$, $(1-e_d)\int p\,d\mu\le\norm y^2/d=M_0+\int(1-sx)d\mu\le w_j+1\le2$, so $\int p\,d\mu\le4$ and $\abs{\int x^rD\,d\mu}\le w_j+4e_d$ for $r\le k$. Since $k\le L/8$, \cref{lem:moment} gives
\[
 1\le(C_M/s)^k\big(5e_d+s^{\lfloor j/8\rfloor}\big).
\]
If $s^{\lfloor j/8\rfloor}\ge5e_d$, then $1\le2C_M^ks^{\lfloor j/8\rfloor-k}$; either $\lfloor j/8\rfloor\le k$, or $2^{\lfloor j/8\rfloor-k}\le2C_M^k$; in both cases $j<8k(3+\log_2C_M)<161k\le K_0k$. If $s^{\lfloor j/8\rfloor}<5e_d$, then $s^k\le10e_dC_M^k\le d^{-\gamma/2}$ by the definition of $k'_{\max}$, so $\log(1/s)\ge\gamma\log d/(2k)$. Then $s^j>\delta$ gives $j<4(A+5)\log d/\log(1/s)\le K_0k$. This proves the claim.

Since $\max\{1,2m\}\le2m+1$, the claim gives on $\mathcal G$, as long as $\max\{1,2m_{t-1}\}\le k'_{\max}$,
\[
 m_t+J+1\le m_{t-1}+2J+2K_0(m_{t-1}+1)+1\le K'(m_{t-1}+J+1),
\]
so $m_t+1\le K'^t(J+1)$ and $\max\{1,2m_t\}\le2K'^t(J+1)\le k'_{\max}$ for $t\le T$ by induction.

Let $\mathcal A'_O$ be the set of $x$ with $\abs{\norm{\Pi_ix}^2/n_i-(1-\lambda_i/2)}\le e_d/4$ for all $i$. By \cref{lem:chi2}, $\N(0,C_B)(\mathcal A'_O)\ge1-2(L+1)e^{-ne_d^2/128}$. Suppose that $\mathcal G$ holds and $\hat X\in\mathcal A'_O$. Let $k=\max\{1,2m_T\}$, so $k\le k'_{\max}$. \Cref{lem:gate} gives $\abs{H(\lambda_i)-(1-\lambda_i/2)}\le4e_d$ for $H=H_{O^\top\hat X}$, so $\abs{\int x^r(H-(1-x/2))\,d\mu}\le4e_d$ for all $r$. \Cref{lem:moment} with $s=\frac12$ gives $1\le4e_d(2C_M)^k\le4e_dC_M^{2k}\le4e_d\,d^{\gamma}/100<1$, a contradiction. Hence $\Prob(\hat X\in\mathcal A'_O)\le\Prob(\mathcal G^c)\le2(L+1)9^Pe^{-ne_d^2/32}$. Averaging over $O$ as in \cref{sec:lower}, some $O$ gives total variation at least
\[
 1-\delta'_d,\qquad\delta'_d=2(L+1)\big(9^Pe^{-ne_d^2/32}+e^{-ne_d^2/128}\big),
\]
and $\delta'_d\to0$ by the argument at the end of \cref{sec:lower}. The oracle lies in $\cS_{A,\eta}(B)$ by \cref{lem:smoothfamily}.

Thus $T_\tau(d,\lfloor d^\beta\rfloor;\cS_{A,\eta})\ge T'_*+1$ once $1-\delta'_d>\tau$. For large $d$, $k'_{\max}\ge c_1\log d$ with $c_1=c_1(\beta)>0$, and $J+1\le C_3(1+u)$ with $C_3$ depending only on $b$. Hence $T'_*\ge\log(\log d/(1+u))/\log K'-C_4$ with $C_4=C_4(A,\beta)$. Together with $T_\tau\ge1$ from \cref{lem:oneround} (choose $q>2/(1-\tau)$), this gives $T_\tau\ge c(1+\logp\frac{\log d}{1+u})$ for some $c=c(A,\beta)>0$: if $\logp\frac{\log d}{1+u}\ge2C_4\log K'+1$, then $T'_*+1\ge\frac{1}{2\log K'}\logp\frac{\log d}{1+u}\ge\frac{1}{4\log K'}(1+\logp\frac{\log d}{1+u})$, and otherwise $1\ge(1+\logp\frac{\log d}{1+u})/(2C_4\log K'+2)$.
\end{proof}

\subsection{Centres and interpolation in the noise level}\label{sec:centres}
Fix an integer $m\ge1$ and let $N=2m+1$, $a=1/N$, $b=1-a^2$, and $t_j,w_j$ as in \cref{lem:quad}. For a seed $g\in\R^d$ and a Borel map $V:[0,\frac12]\to\R^d$ that is meant to approximate $s\mapsto R_sg$, define
\[
 \mathcal C[V](s)=\sqrt b\Big[g-\sum_{j=1}^m\frac{w_j}{t_j}\big(V(st_j/b)-g\big)\Big],\qquad \mathcal C^*(s)=(bI-sB)^{1/2}g,\qquad 0\le s\le\tfrac12 .
\]
The levels $st_j/b$ lie in $[0,\frac12]$ because $t_j\le1-4N^{-2}\le b$.

\begin{lemma}\label{lem:centre}
If $\sup_{s\le1/2}\norm{V(s)-R_sg}\le E$, then $\sup_{s\le1/2}\norm{\mathcal C[V](s)-\mathcal C^*(s)}\le N^2E+(3/5)^{2m}\norm g$.
\end{lemma}
\begin{proof}
If $V$ is replaced by the exact map $s\mapsto R_sg$, then $\mathcal C[V](s)$ changes by at most $N^2E$, because $b\le1$ and $\sum_jw_j/t_j\le N^2$ by \cref{lem:quad}(2). For the exact $V$, on an eigenvector of $B$ with eigenvalue $\lambda$ and with $x=s\lambda/b\le\frac12\cdot\frac98=\frac9{16}$, the factor $(1-t_jx)^{-1}-1$ divided by $t_j$ is $x/(1-t_jx)$. So $\mathcal C[R_\cdot g](s)$ acts on that eigenvector as $\sqrt b\,(1-\sum_jw_jx/(1-t_jx))$, while $\mathcal C^*(s)$ acts as $\sqrt b\sqrt{1-x}$. \Cref{lem:quad}(3) bounds the difference by $(3/5)^{2m}$.
\end{proof}

Let $\vartheta_l=2\pi l/N$ and $\bar s_l=\frac14(1+\cos\vartheta_l)$ for $0\le l\le m$; these are distinct points of $(0,\frac12]$. Let $D_m(\vartheta)=1+2\sum_{j=1}^m\cos(j\vartheta)$.

\begin{lemma}\label{lem:trig}
For vectors $f_0,\dots,f_m\in\R^d$ there is a unique vector polynomial $\mathcal I f$ of degree at most $m$ in $s$ with $\mathcal If(\bar s_l)=f_l$ for all $l$, namely $\mathcal If(\frac14(1+\cos\vartheta))=\frac1N\sum_{l=-m}^mf_{\abs l}D_m(\vartheta-\vartheta_l)$. It satisfies $\sup_{s\in[0,1/2]}\norm{\mathcal If(s)}\le N\max_l\norm{f_l}$. If $\norm{B}\le1$ and $g\in\R^d$, then $\sup_{s\le1/2}\norm{\mathcal I(R_{\bar s_\cdot}g)(s)-R_sg}\le(N+1)2^{-m}\norm g$.
\end{lemma}
\begin{proof}
Let $\omega=e^{2\pi\mathrm i/N}$. For integers $\abs l,\abs h\le m$, $D_m(\vartheta_l-\vartheta_h)=\sum_{j=-m}^m\omega^{j(l-h)}$. Since $j$ runs over a complete set of residues modulo $N$, this sum is $N$ if $l=h$ and $0$ otherwise. The displayed function is a trigonometric polynomial of degree at most $m$, and it is even because $\vartheta_{-l}=-\vartheta_l$ and $D_m$ is even. It is therefore a polynomial of degree at most $m$ in $\cos\vartheta$, hence in $s$; it takes the values $f_{\abs l}$ at $\vartheta_l$. Uniqueness holds because $m+1$ distinct nodes determine a polynomial of degree at most $m$. Since $\abs{D_m}\le N$, each of the $N$ terms has norm at most $\max_l\norm{f_l}$. For the last claim write $R_sg=\sum_{n\le m}s^nB^ng+\varrho(s)$ with $\norm{\varrho(s)}\le\sum_{n>m}2^{-n}\norm g=2^{-m}\norm g$. The polynomial part is reproduced exactly, and the interpolant of $\varrho$ has norm at most $N2^{-m}\norm g$.
\end{proof}

\subsection{Integration by parts}
\begin{lemma}\label{lem:ibp}
Let $\Sigma$ be positive definite, $R=\Sigma^{-1}$ and $Y\sim\N(0,\Sigma)$. Let $e\in C^2(\R^d;\R^d)$ with $\sup\norm{De}<\infty$ and $\sup\norm{D^2e}<\infty$, and let $J=De$. Then
\[
 \E\norm{J(Y)}_\F^2=\E\big\langle e(Y),\,J(Y)RY-\Delta e(Y)\big\rangle .
\]
If moreover $\norm R\le2$, $\sup\norm{De}\le\frac18$, $\sup\norm{D^2e}\le d^{-1/2}$ and $\E\norm Y^2\le d$, then $\E\norm{J(Y)}_\F^2\le\frac54\sqrt d\,(\E\norm{e(Y)}^2)^{1/2}$.
\end{lemma}
\begin{proof}
For a $C^1$ function $f$ with $f$ and $\nabla f$ of at most polynomial growth, $\E[\partial_if(Y)]=\E[f(Y)(RY)_i]$, by integrating $\partial_i$ against the density, whose logarithmic gradient is $-Ry$. Apply this to $f=e_k\,\partial_ie_k$, which, like its gradient, grows at most linearly, and use $\partial_if=(\partial_ie_k)^2+e_k\partial_i^2e_k$. Summing over $i$ and $k$ gives the identity. For the bound, $\norm{J(Y)RY}\le\frac14\norm Y$ and $\norm{\Delta e}\le d\cdot d^{-1/2}$, and the Cauchy--Schwarz inequality gives $\E\norm{J}_\F^2\le(\E\norm e^2)^{1/2}(\frac14\sqrt d+\sqrt d)$.
\end{proof}

\subsection{The sampler for smooth oracles}\label{sec:smooth-upper}
The samplers of \cref{prop:lip} and of the upper bound in \cref{thm:smooth} are instances of the following scheme. Draw seeds $g_1,g_2\sim\N(0,I_d)$ and set $V_1(s)=g_1$, $V_2(s)=g_2$. A round with order $m$ and jitter $\iota\in(0,(2N^2)^{-1}]$ does the following, with $N,a,b,\bar s_l$ as in \cref{sec:centres}.
\begin{enumerate}
\item Draw $\sigma_0,\dots,\sigma_m$ independently, $\sigma_l$ uniform on $[\bar s_l-\iota,\bar s_l]$, independent of everything else.
\item For $i\in\{1,2\}$, $i'=3-i$ and $0\le l\le m$, let $c_{i,l}=\mathcal C[V_{i'}](\sigma_l)$ computed with the seed $g_{i'}$, query $F$ at $(\sigma_l,c_{i,l}\pm ag_i)$, and put $Z_{i,l}=\frac1{2a}\big(F(\sigma_l,c_{i,l}+ag_i)-F(\sigma_l,c_{i,l}-ag_i)\big)$.
\item Replace $V_i$ by $\mathcal I(Z_{i,\cdot})$ from \cref{lem:trig}.
\end{enumerate}
A round makes $4(m+1)$ queries. After the last round, with the order $m$ of that round, draw $\xi\sim\N(0,I_d)$ and output $\hat X=\mathcal C[V_1](\frac12)+a\xi$ computed with the seed $g_1$.

Since $\bar s_m=\frac12\sin^2(\pi/(2N))\ge\frac1{2N^2}$, the levels lie in $[0,\frac12]$. The \emph{ideal probes} are $y^{*\pm}_{i,l}=\mathcal C^*_{i'}(\sigma_l)\pm ag_i$ with $\mathcal C^*_{i'}(s)=(bI-sB)^{1/2}g_{i'}$. Given $\sigma_l$, each is Gaussian with covariance $(bI-\sigma_lB)+a^2I=I-\sigma_lB$, that is, it has the law $P_{\sigma_l}$. The ideal probes are functions of $g_1,g_2$ and the levels only. The ideal output $\mathcal C_1^*(\frac12)+a\xi$ has the law $\N(0,bI-B/2+a^2I)=\N(0,C)$.

For the analysis let $E_V=\max_i\sup_{s\le1/2}\norm{V_i(s)-R_sg_i}$ before a round and $E'_V$ the same quantity after it, and let $\mathcal E_0=\{\norm{g_1},\norm{g_2}\le2\sqrt d\}$. Initially $E_V\le\sup_s\norm{R_s-I}\norm{g_i}\le2\sqrt d$ on $\mathcal E_0$. In a round, an actual probe and the corresponding ideal probe differ by $\Delta=c_{i,l}-\mathcal C^*_{i'}(\sigma_l)$, the same vector for both signs, and on $\mathcal E_0$ \cref{lem:centre} gives
\begin{equation}\label{eq:Delta}
 \norm{\Delta}\le N^2E_V+2(3/5)^{2m}\sqrt d .
\end{equation}
Since $R_{\sigma_l}(y^+-y^-)/(2a)=R_{\sigma_l}g_i$, we have $Z_{i,l}-R_{\sigma_l}g_i=\frac N2\big(e_{\sigma_l}(y^+)-e_{\sigma_l}(y^-)\big)$ for the actual probes $y^\pm$, and $\norm{R_{\sigma_l}-R_{\bar s_l}}\le4\iota$ by \eqref{eq:Rbounds}. By \cref{lem:trig}, on $\mathcal E_0$,
\begin{equation}\label{eq:Enext}
 E'_V\le N\Big(8\iota\sqrt d+N\max_{\pm,i,l}\norm{e_{\sigma_l}(y^\pm_{i,l})}\Big)+2(N+1)2^{-m}\sqrt d .
\end{equation}
Finally, if $E_V$ is the error after the last round, then by \cref{lem:gauss}(1) and \cref{lem:centre}, on $\mathcal E_0$ the conditional total variation between $\hat X$ and the ideal output given everything except $\xi$ is at most $N(N^2E_V+2(3/5)^{2m}\sqrt d)$.

\begin{proof}[Proof of \cref{prop:lip}]
Let $d$ be large. Use $r=\lfloor1/(2\kappa)\rfloor+1$ rounds, each with $m=\lceil20\log d\rceil$ and $\iota=d^{-6}$; then $\iota\le(2N^2)^{-1}$. Let $\mathcal E$ be the event that $\mathcal E_0$ holds and every ideal probe of every round satisfies $\norm{e_{\sigma_l}(y^*)}\le d^{-4}$. Given its level, an ideal probe has law $P_{\sigma_l}$, and the level has density at most $d^6$ on $[0,\frac12]$. By Markov's inequality each ideal probe violates the bound with probability at most $d^8\cdot d^6\int_0^{1/2}\E\norm{e_s(Y_s)}^2ds\le d^{-8}$. There are $4r(m+1)$ ideal probes, so $\Prob(\mathcal E^c)\le4r(m+1)d^{-8}+2e^{-0.8d}$.

On $\mathcal E$, the Lipschitz bound gives $\norm{e_{\sigma}(y^\pm)}\le d^{-4}+d^{-\kappa}\norm\Delta$ for each actual probe. By \eqref{eq:Delta} and \eqref{eq:Enext}, using $(3/5)^{2m}\le d^{-20}$ and $2^{-m}\le d^{-13}$,
\[
 E'_V\le N^4d^{-\kappa}E_V+N^2d^{-4}+8Nd^{-11/2}+2N^2d^{-19.5}+2(N+1)d^{-12.5}\le N^4d^{-\kappa}E_V+2N^2d^{-4}
\]
for $d\ge d_0$. Once $N^4d^{-\kappa}\le\frac12$, after $r$ rounds $E_V\le2\sqrt d\,N^{4r}d^{-r\kappa}+4N^2d^{-4}$. Since $r\kappa>\frac12$ and $N=O(\log d)$, the final bound $N(N^2E_V+2(3/5)^{2m}\sqrt d)$ tends to zero, and so does $\Prob(\mathcal E^c)$. The total variation is at most the sum of the two. The number of queries is $4r(m+1)$.
\end{proof}

\begin{proof}[Proof of the upper bound in \cref{thm:smooth}]
Let $u=\log(1/\eta)$ and $\eta_0=e^{-239}$. If $\eta>\eta_0$, use the sampler of \cref{thm:main}(b$'$), which works for all of $\Fint\supset\cS_{A,\eta}$ with $\lceil\log_2(\frac34\log d)\rceil$ rounds and fewer than $18\log d$ queries. Since $1+u<240$, this number of rounds is at most $C(1+\logp\frac{\log d}{1+u})$.

Let $\eta\le\eta_0$, so $u\ge239$. Put $M=\lceil2\log d\rceil$ and use the scheme above with jitter $\iota=d^{-2}$ and orders $m_1=\min\{\lfloor u\rfloor,M\}$ and $m_{t+1}=\min\{\lfloor3m_t/2\rfloor,M\}$, stopping after the first round with $m_t=M$. Since $m_1\ge3$ and $\lfloor3m/2\rfloor\ge\frac43m$ for $m\ge3$, the orders grow by a factor at least $\frac43$ until they reach $M$. So the number of rounds is at most $2+\log(M/m_1)/\log\frac43\le C(1+\logp\frac{\log d}{1+u})$, and the number of queries is $4\sum_t(m_t+1)\le20M+4T\le50\log d$ for large $d$.

\emph{Good event.} Let $J_s=D_ye_s$. Let $\mathcal E$ be the event that $\mathcal E_0$ holds and every ideal probe $y^*$ at level $\sigma$ in every round satisfies $\norm{e_\sigma(y^*)}\le d^{-3}$ and $\norm{J_\sigma(y^*)}_\F\le d^{-3}$. By \cref{lem:ibp} and the Cauchy--Schwarz inequality in $s$,
\[
 \int_0^{1/2}\E\norm{J_s(Y_s)}_\F^2ds\le\tfrac54\sqrt d\int_0^{1/2}(\E\norm{e_s(Y_s)}^2)^{1/2}ds\le\tfrac58\sqrt d\,\mathcal R(F)^{1/2}\le\tfrac58d^{1/2-A}.
\]
The level of an ideal probe has density at most $d^2$, so by Markov's inequality each ideal probe violates the first bound with probability at most $d^{8}d^{-2A}\le d^{-14}$ and the second with probability at most $d^8\cdot\frac58d^{1/2-A}\le d^{-2.5}$, using $A\ge11$. With at most $50\log d$ probes, $\Prob(\mathcal E^c)\le100\,d^{-2.5}\log d+2e^{-0.8d}$.

\emph{One round.} Assume $\mathcal E$ and let $x=E_V/\sqrt d$ before and $x'=E'_V/\sqrt d$ after a round of order $m$; initially $x\le2$. By \eqref{eq:Delta}, $\norm\Delta\le\sqrt d\,z$ with $z=N^2x+2(9/25)^m$. For an actual probe $y=y^*+\Delta$, the Lipschitz bound gives $\norm{e_\sigma(y)}\le d^{-3}+\eta\sqrt d\,z$, and Taylor's formula with integral remainder at $y^*$ gives $\norm{e_\sigma(y)}\le d^{-3}+d^{-3}\sqrt dz+\frac12d^{-1/2}d\,z^2$. Hence, by \eqref{eq:Enext} with $\iota=d^{-2}$,
\[
 x'\le8Nd^{-2}+N^2d^{-7/2}+N^2\min\{\eta z,\ d^{-3}z+z^2/2\}+2(N+1)2^{-m}.
\]
In the first round use $z\le2N^2+1\le3N^2$ and the first term of the minimum. In later rounds, where $x\le1$, use $z^2/2\le N^4x^2+4(9/25)^{2m}$ and $d^{-3}z\le(N^2+2)d^{-3}$. Since $N\ge3$, in both cases
\[
 x'\le N^6\big(d^{-2}+2^{-m}+\eta\big)\ \text{(first round)},\qquad x'\le N^6\big(d^{-2}+2^{-m}+x^2\big)\ \text{(later rounds)}.
\]

\emph{Induction.} We show $x'\le e^{-m/2}$ after each round of order $m$. Since $m\le M\le2\log d+1$, $d^{-2}\le e^{1-m}$, and $2^{-m}\le e^{-2m/3}$. In the first round $\eta\le e^{-m}$. In a later round the previous order $m_p$ satisfies $m\le\frac32m_p$, so by induction $x^2\le e^{-m_p}\le e^{-2m/3}$. In both cases $x'\le(e+2)(2m+1)^6e^{-2m/3}\le e^{-m/2}$, because $15(2m+1)^6\le e^{m/6}$ for all $m\ge239$ and $m\ge m_1\ge239$ when $\log d\ge120$.

\emph{Output.} After the last round, $m=M$ and $E_V\le\sqrt d\,e^{-M/2}\le d^{-1/2}$. The conditional total variation of the output from the ideal output is at most $N(N^2d^{-1/2}+2(3/5)^{2M}\sqrt d)\le2N^3d^{-1/2}$ on $\mathcal E$, with $N=2M+1$. Hence the total variation from $\N(0,C)$ is at most $2N^3d^{-1/2}+100d^{-2.5}\log d+2e^{-0.8d}\to0$, uniformly in $\eta$ and $B$.
\end{proof}

\begin{remark}
In both samplers of this section no total variation replacement of probes is needed. The actual probes are compared with the ideal probes through the derivative bounds on the residual, and the good event is defined through the ideal probes only, which depend on the seeds and the levels and not on the replies. This is where the regularity of the residual enters.
\end{remark}

\section{Computer checks and floating point}\label{sec:numerics}

\subsection{The supplementary scripts}
The proofs above are complete without computer help. The supplementary files contain six Python scripts that check the finite inequalities and identities used in the proofs, evaluate the explicit constants, and illustrate the arithmetic requirements of the sampler. They use only the Python standard library, \texttt{sympy} and \texttt{mpmath}. Exact rational arithmetic is used wherever an inequality is claimed for all parameters in a finite range.
\begin{enumerate}
\item \texttt{lower\_bound\_checks.py}: the node separation in \cref{lem:extrap} for $2\le L\le400$ and all $1\le k\le L/2$; the Lebesgue-function bound $(8k/s)^k/k!$ at $X=2/s$ (exact); the gate algebra of \cref{lem:gate} on a rational grid (the worst ratio is exactly $4$); the chi-square tail of \cref{lem:chi2} at many $(n,x)$ (largest ratio of the probability to the bound $0.4952$); the node selection in \cref{lem:moment} for $8\le L\le600$; and elementary inequalities.
\item \texttt{upper\_bound\_checks.py}: \cref{lem:lagrange} for $N\le140$ (exact integers); the identity and coefficient bound of \cref{lem:bias} in $1764$ exact rational cases (largest ratio $0.0624$); $\abs{\binom{1/2}{j}}\le\frac12j^{-3/2}$ for $j\le3000$; the numerical constants of \cref{sec:upper}; scalar runs of the full doubling scheme in $400$- and $800$-digit arithmetic at $d=10^{24}$ and $d=10^{48}$, with every recovered value $v_{a,i}$ perturbed by $\pm2\theta$, in which every stage stays within the bounds of \cref{lem:induction}; and the bound $\varepsilon_d$ of \cref{thm:main}(b$'$) at $A=11$.
\item \texttt{transfer\_checks.py}: the identities of \cref{lem:velocity}, symbolically with \texttt{sympy}.
\item \texttt{smooth\_checks.py}: \cref{lem:quad} at $80$ digits for $m\le40$, including the centre error with exact resolvents; the series \eqref{eq:sqrtidentity}; the cardinal property and the bound $\abs{D_m}\le N$ of \cref{lem:trig}; the identity of \cref{lem:ibp} for polynomial fields by exact Gaussian moments; the constant $6400$ in the proof of \cref{lem:smoothfamily}; and the variances in \cref{lem:oneround}.
\item \texttt{explicit\_constants.py}: the values of $\log d$ in \cref{rem:constants}.
\item \texttt{binary64\_demo.py}: the experiment of \cref{sec:float}.
\end{enumerate}
Each script prints its results, and the expected output is stored next to it.

\subsection{Floating point}\label{sec:float}
The sampler of \cref{thm:main}(b$'$) is an exact-arithmetic construction. At stage $k$ it interpolates at $3k$ levels in $[0,h]$ with $h=\frac1{12}d^{-13/(25k)}$ and reads off coefficients up to $s^{2k-1}$. The interpolation weights are large: the proof bounds them by $(4e)^{3k}(10/(9h))^{2k}\le d^{10.3}$, and they do grow exponentially in $k$. A rounding error in a reply, or in the arithmetic, is multiplied by these weights. In binary64 arithmetic the unit roundoff is about $1.1\cdot10^{-16}$, so accuracy is lost once the weights reach about $10^{16}$.

To illustrate, \texttt{binary64\_demo.py} runs the sampler in one eigencoordinate with eigenvalue $1$, seeds $g_1=1$, $g_2=-\frac34$, every perturbation $\xi_{a,i}=\frac12$, $\rho=\frac{19}{20}$, and the exact oracle $F(s,y)=y/(1-s)$ evaluated in the working arithmetic. Interpolation coefficients are computed by Newton divided differences. It reports the error of the final centre, before the last Gaussian perturbation, against its ideal value $\sqrt{63/64-1/2}\,g_1$.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$d$ & queries & error in binary64 & error with 220 digits\\
\midrule
64 & 28 & $4.1\cdot10^{-3}$ & $4.1\cdot10^{-3}$\\
256 & 72 & $1.2\cdot10^{-2}$ & $1.0\cdot10^{-4}$\\
65536 & 164 & $8.0\cdot10^{16}$ & $1.6\cdot10^{-7}$\\
\bottomrule
\end{tabular}
\end{center}
At $d=65{,}536$ the binary64 computation is meaningless while the high-precision computation is accurate. The exact numbers depend on the interpolation routine, but the loss of all significant digits does not. The upper bound of \cref{thm:main}(b$'$) is therefore a statement about exact arithmetic. Whether a sampler with $O(\log\log d)$ rounds exists that is also stable in fixed precision is open. The smooth-oracle scheme of \cref{sec:smooth-upper} interpolates on a grid with Lebesgue constant at most $N$, and its amplification factors are polynomial in $\log d$ (\cref{lem:centre,lem:trig}), but it needs the regularity assumptions of \cref{thm:smooth}. We have not tested it in floating point.

\section{Discussion}\label{sec:discussion}

\emph{Scope.} The theorems compare two oracle models on one family of targets. In the first model the oracle returns the exact score. In the second it is any function whose excess denoising loss is below $d^{-2A}$, possibly with derivative bounds. The lower bounds are attained by oracles that agree with a polynomial truncation of the score on a set of overwhelming probability and are cheaper elsewhere. A trained network need not behave like this. The results show only that a bound on the loss alone, however small, does not certify fast sampling, and that the gap between one round and order $\log\log d$ rounds is caused by the oracle model.

\emph{Asymptotics.} The results are asymptotic and the constants are poor. With the constants of the proofs, the lower bound of \cref{thm:main}(b) proves the need for a second round only when $\log d$ is at least about $1.6\cdot10^4$, and the upper bound guarantees total variation below $0.05$ only when $\log d\ge510$. The constants in \cref{thm:smooth} are not explicit, because they depend on the derivatives of the cutoff functions $a$ and $b$. Nothing here bears on the dimensions of practice.

\emph{Arithmetic.} The upper bound of \cref{thm:main}(b$'$) uses exact real arithmetic and fails in binary64 already at $d=65{,}536$ (\cref{sec:float}). The required accuracy $d^{-22}$ of the oracle is also far beyond what training achieves.

\emph{The exponent.} The lower bound holds for every $A>0$ and the upper bound for $A>10.58$. The behaviour for small $A$ is open. For losses of moderate polynomial size, such as $d^{-2}$, our methods give only the lower bound.

\emph{Open problems.}
\begin{enumerate}
\item Find a sampler with $O(\log\log d)$ rounds for $\Fint$ that is stable in floating point, or prove that none exists under a model of rounding.
\item Determine the round complexity for $\Fint$ when $A\le10.58$.
\item For residuals that are only $\eta$-Lipschitz, without the second-derivative bound, the lower bound of \cref{thm:smooth} applies, and \cref{prop:lip} gives a bounded number of rounds when $\eta=d^{-\kappa}$. Determine the rate in between.
\item Extend the results to condition numbers larger than $2$ and to non-Gaussian targets.
\item Our lower bounds do not require the oracle to be the family of scores of the noised versions of one fitted distribution. Determine the round complexity under this additional constraint.
\end{enumerate}

\bibliographystyle{amsplain}
\begingroup\sloppy
\bibliography{diffusion-sampling-rounds}

@misc{ho2020ddpm,
  author       = {Ho, Jonathan and Jain, Ajay and Abbeel, Pieter},
  title        = {Denoising Diffusion Probabilistic Models},
  year         = {2020},
  howpublished = {arXiv:2006.11239},
  note         = {\url{https://arxiv.org/abs/2006.11239}}
}

@inproceedings{song2021sde,
  author       = {Song, Yang and Sohl-Dickstein, Jascha and Kingma, Diederik P. and Kumar, Abhishek and Ermon, Stefano and Poole, Ben},
  title        = {Score-Based Generative Modeling through Stochastic Differential Equations},
  booktitle    = {International Conference on Learning Representations},
  year         = {2021},
  note         = {arXiv:2011.13456}
}

@misc{lipman2022flow,
  author       = {Lipman, Yaron and Chen, Ricky T. Q. and Ben-Hamu, Heli and Nickel, Maximilian and Le, Matt},
  title        = {Flow Matching for Generative Modeling},
  year         = {2022},
  howpublished = {arXiv:2210.02747},
  note         = {\url{https://arxiv.org/abs/2210.02747}}
}

@misc{xun2026query,
  author       = {Xun, Zhiyang and Price, Eric},
  title        = {Query Lower Bounds for Diffusion Sampling},
  year         = {2026},
  howpublished = {arXiv:2604.10857},
  note         = {\url{https://arxiv.org/abs/2604.10857}}
}

@misc{chen2026settling,
  author       = {Chen, Fan and Chen, Sitan and Chewi, Sinho and Lu, Jianfeng and Wang, Liye and Zhang, Matthew S.},
  title        = {Settling the Query Complexity of Diffusion Model Sampling},
  year         = {2026},
  howpublished = {arXiv:2612.31494},
  note         = {\url{https://arxiv.org/abs/2612.31494}}
}

@misc{wang2026score,
  author       = {Wang, Shihao and Zhang, Xueru},
  title        = {Score Accuracy and the Query Complexity of Diffusion Sampling},
  year         = {2026},
  howpublished = {arXiv:2612.27482},
  note         = {\url{https://arxiv.org/abs/2612.27482}}
}

@misc{kou2026parallel,
  author       = {Kou, Yiwen and Wang, Yimeng},
  title        = {Lower Bounds for Parallel Diffusion Sampling},
  year         = {2026},
  howpublished = {arXiv:2610.09166},
  note         = {\url{https://arxiv.org/abs/2610.09166}}
}

@article{nemirovski1994,
  author       = {Nemirovski, A.},
  title        = {On Parallel Complexity of Nonsmooth Convex Optimization},
  journal      = {Journal of Complexity},
  volume       = {10},
  number       = {4},
  pages        = {451--463},
  year         = {1994},
  doi          = {10.1006/jcom.1994.1025}
}

@article{carmon2020,
  author       = {Carmon, Yair and Duchi, John C. and Hinder, Oliver and Sidford, Aaron},
  title        = {Lower Bounds for Finding Stationary Points {I}},
  journal      = {Mathematical Programming},
  volume       = {184},
  number       = {1-2},
  pages        = {71--120},
  year         = {2020},
  doi          = {10.1007/s10107-019-01406-y}
}

@article{chewi2024query,
  author       = {Chewi, Sinho and de Dios Pont, Jaume and Li, Jerry and Lu, Chen and Narayanan, Shyam},
  title        = {Query Lower Bounds for Log-concave Sampling},
  journal      = {Journal of the ACM},
  volume       = {71},
  number       = {4},
  pages        = {1--42},
  year         = {2024},
  doi          = {10.1145/3673651},
  note         = {arXiv:2304.02599}
}

@misc{zhou2026gaussian,
  author       = {Zhou, Huanjian and Suzuki, Taiji},
  title        = {On Complexity of {G}aussian Sampling},
  year         = {2026},
  howpublished = {arXiv:2610.20492},
  note         = {\url{https://arxiv.org/abs/2610.20492}}
}

@misc{dogariu2026sharp,
  author       = {Dogariu, Evan},
  title        = {Sharp Lower Bounds for Parallel Log-Concave Sampling},
  year         = {2026},
  howpublished = {arXiv:2611.15849},
  note         = {\url{https://arxiv.org/abs/2611.15849}}
}

@misc{liu2026smoothed,
  author       = {Liu, Jingbo},
  title        = {Smoothed Score Queries and the Complexity of Sampling},
  year         = {2026},
  howpublished = {arXiv:2605.27769},
  note         = {\url{https://arxiv.org/abs/2605.27769}}
}

@misc{becker2026elliptic,
  author       = {Becker, Cole and Kargin, Taylan and Hassibi, Kimia and Ozdaglar, Asuman and Parrilo, Pablo A.},
  title        = {Elliptic Sampling: Optimal Interpolant Schedules for {G}aussians and Beyond},
  year         = {2026},
  howpublished = {arXiv:2611.18542},
  note         = {\url{https://arxiv.org/abs/2611.18542}}
}

@article{kung1976,
  author       = {Kung, H. T.},
  title        = {New Algorithms and Lower Bounds for the Parallel Evaluation of Certain Rational Expressions and Recurrences},
  journal      = {Journal of the ACM},
  volume       = {23},
  number       = {2},
  pages        = {252--261},
  year         = {1976},
  doi          = {10.1145/321941.321945}
}

@misc{openai2026subpoly,
  author       = {{OpenAI}},
  title        = {Subpolynomial Query Complexity for Well-Conditioned Log-Concave Sampling},
  year         = {2026},
  howpublished = {Preprint},
  month        = {September},
  note         = {\url{https://github.com/openai/math/blob/main/preprints/Subpolynomial-query-complexity-for-well-conditioned-log-concave-sampling-September-26-2026/article.pdf}}
}
\endgroup

\end{document}